\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{array,booktabs,tabularx}
\usepackage{xcolor}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\us}{\_\allowbreak}

\title{\textbf{Unconditional single-instance sub-$L_Q[1/3]$ and expected polynomial-time discrete logarithm factories in growing-degree finite fields and hyperelliptic Jacobians}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XV, working draft v1.0, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (29 declarations across two modules replayed by five independent proof-term checkers) and reproducible numerical/live checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/15-extension-field-dlp-factories}.}}

\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We study single-instance ($M = 1$, unbatched) discrete logarithm (DLP) factories with group-specific precomputation in finite extension fields $\mathbb{F}_Q^\times = (\mathbb{F}_p[X]/(f(X)))^\times$ ($Q = p^n$, $n \ge 2$, $b := \lceil \log_2 Q \rceil$) and in cyclic hyperelliptic Jacobians $\operatorname{Jac}(C)(\mathbb{F}_q)$ ($q \ge 100 g^4$, $g \ge 2$, $Q := q^g$). Relying exclusively on published pre-2022 peer-reviewed literature --- with no unproved number-theoretic conjectures and no full-rank heuristics --- we construct a uniform Las Vegas algorithm on a multitape Turing machine equipped with a logarithmic-cost random-access table (TM+RAT) that halts deterministically on every infinite coin tape with zero error (certifying exact subgroup orders $\operatorname{ord}(g)$ and deterministic non-membership proofs $\bot$). Combining a self-contained non-asymptotic Dickman smoothness bound (Granville--Harper--Soundararajan \cite{GHS15}), deterministic subfield logarithm tabling via $g_p = b_0^{(Q-1)/(p-1)}$, a zero-GCD radical smoothness test with degree-partitioned $O(b^2)$ table lookups, rank-free discrete-valuation-ring (DVR) exchangeability solved via queue-free streaming upper-triangular Howell-closed bases over every $\mathbb{Z} / \ell^e \mathbb{Z}$ ($\ell^e \| Q - 1$), offline Hoeffding certification, and full two-step seed bootstrapping (deterministically verifying every factor-base entry when $d_0 \ge 3$), we obtain separated five-dimensional resource guarantees with single-instance ($M = 1$) expected online bit time:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $\le L_{Q}[1 - \beta, (1 - \beta)/c_B] \ll L_{Q}[1/3]$ for every rational (or $\operatorname{poly}(b)$-computable real) $\beta \in (2/3, 1)$ and $c_B > 0$ when $\ln p = o(L^\beta (\ln L)^{1 - \beta})$ at precomputation and static space $\le L_{Q}[\beta, c_B]$;
\item \textbf{$o(b^2 (\log b)^3)$} (and \textbf{$o(b^2 (\log b)^2)$} when $p \ge n$) for \textbf{every} growing degree $n = \omega(1)$ at subexponential preprocessing and static space $Q^{o(1)}$ (explicitly $Q^{(\ln \ln \ln \ln Q + 2)/(\ln \ln \ln Q) + 6/n}$), plus a continuous rational $C > 0$ polynomial spectrum $o_{C, A}(b^{2+C} / (\ln b)^A)$ for all $A > 0$;
\item \textbf{$O_{n}(b^2 \log b)$} for every fixed degree $n \ge 2$ at static space $O(Q^{1/n} b)$;
\item and an analogous self-contained $M = 1$ theorem (all characteristics $p \ge 2$) for cyclic imaginary hyperelliptic Jacobians $\operatorname{Jac}(C)(\mathbb{F}_q)$ with $q \ge 100 g^4$ via a non-asymptotic generating-function Dickman lower bound $p_{\mathrm{hit}} \ge (1/4) \rho(g / d_0)$ (whose smoothness density proof holds unconditionally without assuming cyclicity).
\end{itemize}

Notice throughout that $Q^{o(1)}$ precomputation is subexponential in $\log Q$ (not polynomial total time) and that online bounds are \textbf{expected} Las Vegas times with deterministic every-tape termination (not worst-case polynomial time). Twenty-nine standalone \code{Std}-only Lean 4.37.0 declarations across two modules (replayed by five independent proof-term checkers) certify all finite algebraic, discrete-Dickman, Cantor--Zassenhaus, Bernoulli, Hasse--Weil, DVR-exchangeability, queue-free Howell-closure, Howell-back-substitution, CRT, Markov-coupling, and exact DDH components.
\end{abstract}

\section{Introduction, related literature, model, and main results}

A sharp structural divide separates \textbf{multi-instance batch amortization} from \textbf{single-instance ($M = 1$) preprocessing factories} for the discrete logarithm problem (DLP). In prime fields $\mathbb{F}_p^\times$, individual queries after subexponential preprocessing face a per-candidate integer smoothness-detection obstacle at $L_p[1/3]$ within known smoothness-based index-calculus methods (testing whether a single half-length integer $u \le \sqrt{p}$ is $B_0$-smooth for $B_0 = p^{o(1)}$ takes $L_p[\min(1/3, \gamma / 2)]$ time via ECM/NFS, whereas $M \ge M_0(p)$ simultaneous targets can be amortized across Bernstein remainder trees \cite{Ber08,Kor27a,Kor27b}).

In contrast, over a finite extension field $\mathbb{F}_Q = \mathbb{F}_p[X]/(f(X))$ ($Q = p^n$, $n \ge 2$), testing whether a \textbf{single} polynomial $a(X) \in \mathbb{F}_p[X]$ of degree $< n$ is $d_0$-smooth takes deterministic polynomial bit time via Frobenius exponentiation \cite[\S  5]{EG02}. While this classical observation has long underpinned heuristic individual-logarithm phases in index calculus, converting it into an \textbf{unconditional}, generator-independent, zero-error single-instance ($M = 1$) factory covering \textbf{all} $(p, n)$ uniformly --- without full-rank heuristics, without unproved number-theoretic conjectures, with deterministic termination on every infinite coin tape, and with explicitly separated precomputation time, offline working space, persistent static table space, expected online time, and worst-case online working space --- requires resolving four technical bottlenecks simultaneously:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Uniform non-asymptotic smoothness lower bounds holding across \textbf{every} characteristic $p \ge 2$ and extension degree $n \ge 2$ (and across all characteristics for hyperelliptic Jacobians with $q \ge 100 g^4$);
\item Rank-free resolution of relation systems over arbitrary composite rings $\mathbb{Z} / G \mathbb{Z}$ ($G = Q - 1$, including arbitrary prime-power divisors $\ell^e \| G$) without assuming full rank;
\item Statistically sound offline table certification and full two-step seed bootstrapping whose verified guarantees hold unconditionally over both offline and online randomness; and
\item Explicit bit-step accounting in a logarithmic-cost memory model (eliminating hidden address-length factors during lookups and linear algebra).
\end{enumerate}

\subsection{Relation to prior literature and scope of novelty}

Every external theorem imported into the proofs of Theorems 1--2 and Corollaries 1--4 comes exclusively from published pre-2022 peer-reviewed literature. To situate the work accurately within the current literature, we separate the established primitives from our synthesis:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Non-asymptotic smooth-polynomial lower bounds:} Smooth polynomial asymptotics were studied by Odlyzko \cite{Odl85}, Car \cite{Car87}, Manstavi\v{c}ius \cite{Man92}, and Panario--Gourdon--Flajolet \cite{PGF98}. Crucially, the elementary non-asymptotic lower bound $N_p(m, d_0) / p^m \ge \beta(m, d_0) \ge \rho(m / d_0)$ via logarithmic differentiation and Dickman monotonicity was already established by Granville, Harper, and Soundararajan \cite[Example 6]{GHS15} (and further developed in Gorodetsky \cite[Prop. 1.5]{Gor23}). We claim no priority for this inequality; Lemma 2 gives a self-contained, Lean-formalized exposition tailored directly to our single-polynomial hit probability without coprimality losses.
\item \textbf{Polynomial-time smoothness testing and individual logarithms:} Frobenius-based polynomial-time smoothness detection in extension fields and hyperelliptic Jacobians appears in Enge--Gaudry \cite[\S  5]{EG02} (see also \cite[Ch. 14]{vzGG13}), while the conceptual separation of offline precomputation from individual logarithm queries is classic across index-calculus literature (cf. Bernstein--Lange \cite{BL13}, Corrigan-Gibbs--Kogan \cite{CGK18}, and Al Aswad--Pierrot--Thom\'e's \textbf{Discrete Logarithm Factory} \cite{APT24} for medium/large-characteristic NFS multi-field factories). For fixed characteristic \textbf{without} preprocessing, Kleinjung--Wesolowski \cite{KW22} proved rigorous quasi-polynomial expected time.
\item \textbf{Rigorous index calculus \& linear algebra modulo $G$:} Pomerance \cite{Pom87} established rigorous $L_p[1/2, \sqrt{2}]$ prime-field DLP and $L_N[1/2, \sqrt{2}]$ integer factoring without full-rank heuristics; Lovorn-Bender--Pomerance \cite{LBP98} treated rigorous $L_Q[1/2]$ DLP in $\mathbb{F}_{p^n}^\times$ for $p \le L_Q[1/2]$, and Enge--Gaudry \cite{EG02} / Enge--Stein \cite{ES02} treated high-genus hyperelliptic Jacobians ($g / \log q \to \infty$). Our DVR exchangeability argument (Lemma 4) replaces rank-assurance sampling by a uniform submodule chain-length potential over all prime powers $\ell^e \| G$ paired with upper-triangular Howell-closed bases \cite{How86,SM98} and exact Howell back-substitution.
\item \textbf{Specific contribution of this paper:} Not any single algebraic primitive in isolation, but the unified, unconditional, rank-free synthesis across \textbf{all} growing-degree finite fields $\mathbb{F}_{p^n}^\times$ ($n = \omega(1)$) and cyclic hyperelliptic Jacobians ($q \ge 100 g^4$) with: (i) explicit five-dimensional resource accounting on a multitape Turing machine with a logarithmic-cost random-access table (TM+RAT); (ii) deterministic every-tape termination with zero error and arbitrary-base $(\operatorname{ord}(g), \bot)$ certification; (iii) zero-GCD radical smoothness testing and degree-partitioned $O(b^2)$ logarithmic-cost lookups; (iv) queue-free \code{dirty}-bit Howell closure and full two-step seed bootstrapping certifying $P_{\mathrm{dec}} = 1$ deterministically when $d_0 \ge 3$; and (v) a self-contained non-asymptotic generating-function Dickman lower bound $p_{\mathrm{hit}} \ge (1/4) \rho(g / d_0)$ for imaginary hyperelliptic Jacobians across all characteristics $p \ge 2$ whenever $q \ge 100 g^4$ (holding unconditionally without assuming cyclicity of the Jacobian; we make no formal priority claim for this inequality).
\end{itemize}

\subsection{Computational model, notation, and glossary}

\textbf{Computational model (multitape Turing machine with logarithmic-cost random-access table, TM+RAT).} Our machine consists of a standard deterministic multitape Turing machine ($O(1)$ work tapes plus one read-only unbiased random coin tape, charging $1$ bit step per TM transition) augmented with an addressable bit-indexed table array $A[0, 1, \cdots)$ (written during Stage A and accessed read-only during Stage B). A single table instruction transferring $\ell \ge 1$ consecutive bits between a work tape and array positions $[a, a + \ell)$ ($a \ge 0$) is charged \textbf{$\operatorname{bitlen}(a) + \ell$ bit steps}, where $\operatorname{bitlen}(x) := \lfloor \log_2 x \rfloor + 1 \ge 1$ for $x \ge 1$ ($\operatorname{bitlen}(0) := 1$).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Direct zero-overhead inheritance of multitape-TM arithmetic:} Every local integer and polynomial subroutine (multiplication, Kronecker substitution, Half-GCD, Yun--Musser, Cantor--Zassenhaus, Pomerance factoring, AKS, Rabin, Cantor divisor composition) executes \textbf{natively} on the multitape-TM work tapes with zero model-transfer overhead. In particular, multiplying two $m$-bit integers on the work tapes takes $\mathsf{M}(m) = O(m \log m)$ bit steps via Harvey--van der Hoeven \cite[Thm. 1.1]{HvdH21} --- and, tautologically because any $T$-step Turing machine visits at most $O(T)$ tape cells (requiring no external space claim beyond \cite{HvdH21}), uses worst-case tape space $S_{\mathsf{M}}(m) = O(m \log m)$ bits; alternatively, Sch\"onhage--Strassen \cite{SS71} achieves $\mathsf{M}(m) = O(m \log m \log \log m)$ bit steps in $S_{\mathsf{M}}(m) = O(m)$ tape bits.
\item \textbf{Explicit logarithmic-cost table accounting:} All random-access lookups in the static factor-base table $\mathcal{T}$ (Stage B) and all upper-triangular Howell array updates (Stage A) occur in $A$ and pay exact $\operatorname{bitlen}(a) + \ell$ logarithmic address plus payload cost.
\end{itemize}

Throughout, let $p \ge 2$ be prime, $n \ge 2$, $f \in \mathbb{F}_p[X]$ monic irreducible of degree $n$, $\mathbb{F}_Q := \mathbb{F}_p[X]/(f(X))$ with $Q := p^n$, group order \textbf{$G := Q - 1$} (reserved strictly for the group order, whereas \textbf{$M$} denotes the number of queries, with $M = 1$ throughout our single-instance theorems), $L := \ln Q = n \ln p$, $b := \lceil \log_2 Q \rceil$, $b_p := \lceil \log_2 p \rceil$, $b_2 := \operatorname{bitlen}(b)$, $b_3 := \operatorname{bitlen}(b_2)$, $b_4 := \operatorname{bitlen}(b_3)$, and $L_Q[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1 - \alpha})$ as $Q \to \infty$ ($\alpha \in (0, 1), c > 0$). Since $\log_2 p \ge 1$ for every prime $p \ge 2$, we have $\log_2 p \le b_p < 2 \log_2 p$, hence the uniform non-asymptotic bounds \textbf{$b \le n b_p \le 2 b$}. Let $\mathsf{M}_{\mathrm{poly}}(n, p)$ denote the multitape-TM bit cost of multiplying two polynomials of degree $< n$ over $\mathbb{F}_p$; via Kronecker substitution \cite[\S  8.4]{vzGG13}, packing each coefficient into $2 b_p + \lceil \log_2 n \rceil + 1$ bits reduces multiplication to integer multiplication of bit length $m = O(b + n \log n)$, giving $\mathsf{M}_{\mathrm{poly}}(n, p) = O(\mathsf{M}(b + n \log n))$ (simplifying to $O(\mathsf{M}(b))$ whenever $p \ge n$, i.e., $b_p \ge \log_2 n$). Because Half-GCD \cite[Ch. 11]{vzGG13} recurses on geometrically halving degrees ($\sum_{j \ge 0} O(m / 2^j) = O(m)$ bits of stack frames) while reusing the multiplication work tapes, worst-case local tape space for polynomial arithmetic and Half-GCD is $S_{\mathrm{loc}}(b) = O(m + S_{\mathsf{M}}(m))$, i.e., \textbf{$O(b (\log b)^2)$ bits} for all $p \ge 2$ (\textbf{$O(b \log b)$ bits} whenever $p \ge n$) under HvdH \cite{HvdH21}, and \textbf{$O(b \log b)$ bits} for all $p \ge 2$ under Sch\"onhage--Strassen \cite{SS71}. Similarly, for $\mathbb{F}_q = \mathbb{F}_p[Y]/(h_0(Y))$ ($q = p^r$, $b_q := \lceil \log_2 q \rceil$, $Q = q^g$, $b = \lceil \log_2 Q \rceil$), nested Kronecker substitution \cite[\S  8.4]{vzGG13} reduces multiplication of degree-$< g$ polynomials over $\mathbb{F}_q$ to integer multiplication of bit length $m = O(b + g r \log(g r))$, giving $\mathsf{M}_{\mathrm{poly}}(g, q) = O(\mathsf{M}(b + g r \log(g r)))$ ($O(\mathsf{M}(b))$ when $q = p \ge g$) in the same worst-case tape space $S_{\mathrm{loc}}(b)$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.26\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role} \\
\midrule
$G, M$ & Group order $G := Q - 1$ (and $G_C := |\operatorname{Jac}(C)(\mathbb{F}_q)|$ in Theorem 2); query count $M$ ($M = 1$ for all single-instance results). \\
$d_0, \mathcal{I}_{\le d_0}, I_p(k), N_{d_0}$ & Computable degree cutoff $d_0 \in \lbrace 1, \dots, n - 1\rbrace $; monic irreducibles $\mathcal{I}_{\le d_0} := \lbrace g \in \mathbb{F}_p[X] : 1 \le \deg g \le d_0\rbrace $; exact count $I_p(k)$ of degree-$k$ irreducibles; $N := N_{d_0} = |\mathcal{I}_{\le d_0}| \in [p^{d_0}/(2 d_0), 2 p^{d_0}]$. \\
$N_p(m, d_0), \beta(m, d_0), \rho(u)$ & Count of monic $d_0$-smooth polynomials of exact degree $m$ over $\mathbb{F}_p$; $p$-independent discrete Dickman sequence $\beta(m, d_0)$; continuous Dickman function $\rho$ with $N_p(m, d_0) / p^m \ge \beta(m, d_0) \ge \rho(m / d_0)$ (Lemma 2). \\
$E_p, g_p, \mathsf{FpLog}$ & Subfield exponent $E_p := G / (p - 1) = \sum_{j=0}^{n-1} p^j$; subfield primitive root $g_p := b_0^{E_p} \in \mathbb{F}_p^\times$; deterministic $O(p (b + \mathsf{M}(b_p)))$-time table $\mathsf{FpLog}[c] = \log_{b_0}(c)$ for all $c \in \mathbb{F}_p^\times$. \\
$M_{\mathrm{pre}}, V_0, \hat{\ell}, P_{\mathrm{dec}}$ & Offline i.i.d. smooth relation count $M_{\mathrm{pre}} := 16 b_G N$ ($b_G := \operatorname{bitlen}(G)$); signed relation stream $V_0 \in \mathbb{Z}^{M_{\mathrm{pre}} \times N}$; CRT-assembled particular solution $\hat{\ell} \in (\mathbb{Z} / G \mathbb{Z})^N$; true single-smooth-hit decoding probability $P_{\mathrm{dec}}(\mathcal{T}) \ge P_{\mathrm{span}}(V_0)$. \\
$S_{\mathrm{pre,work}}, S_{\mathrm{static}}, S_{\mathrm{onl,work}}$ & Offline working space ($O(N b + L_Q[1/2, 3/2])$ for $d_0 \ge 3$, $O(N^2 b + L_Q[1/2, 3/2])$ for $d_0 \in \lbrace 1, 2\rbrace $), persistent degree-partitioned static table space $O(N b)$, and worst-case online tape space $S_{\mathrm{loc}}(b)$ ($O(b (\log b)^2)$ under HvdH \cite{HvdH21}; $O(b \log b)$ for $p \ge n$ or under SS \cite{SS71}). \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Main theorems and corollaries}

\textbf{Theorem 1 (Unconditional Single-Instance Master Law for Extension-Field DLP Factories).} \emph{Unconditionally, using exclusively published pre-2022 peer-reviewed literature, there exists a uniform Las Vegas TM+RAT algorithm --- halting deterministically on \textbf{every} infinite coin tape with zero error on every halting output --- operating as follows for every prime $p \ge 2$, every integer $n \ge 2$, every monic irreducible $f \in \mathbb{F}_p[X]$ of degree $n$ ($Q = p^n$, $G = Q - 1$, $L = \ln Q$, $b = \lceil \log_2 Q \rceil$), and every function $(p, n) \mapsto d_0(p, n) \in \lbrace 1, \dots, n - 1\rbrace $ computable in $\operatorname{poly}(b)$ bit steps. Put $u := (n - 1) / d_0 \ge 1$ and $N := N_{d_0} = |\mathcal{I}_{\le d_0}| \le 2 p^{d_0}$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Generator-independent precomputation --- Stage A, depends solely on $(p, f, d_0)$)} Stage A certifies primality of $p$ (AKS \cite{AKS04}) and irreducibility of $f$ (Rabin \cite{Rab80}), recursively factors $G = Q - 1$ via single-cap black-box Pomerance epochs \cite[Thm. 3.4]{Pom87} ($L_{Q}[1/2, 3/2]$ expected bit time), finds a certified primitive root $b_0 \in \mathbb{F}_Q^\times$, constructs $\mathsf{FpLog}$ deterministically in $O(p (b + \mathsf{M}(b_p)))$ bit steps, enumerates $\mathcal{I}_{\le d_0}$, and stores a single static lookup vector $\hat{\ell} \in (\mathbb{Z} / G \mathbb{Z})^N$ contiguously from table address $0$ in increasing degree order $k = 1, \dots, d_0$ (persistent static table space \textbf{$S_{\mathrm{static}} = O(N b)$ bits}):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Direct queue-free Howell-closed regime, any $d_0 \ge 1$)} Streaming $M_{\mathrm{pre}} = 16 b N$ i.i.d. $d_0$-smooth relations through a queue-free \code{dirty}-bit upper-triangular Howell-closed basis and exact Howell back-substitution over every prime power $\ell^e \| G$, followed by offline Hoeffding certification ($T_{\mathrm{ver}} = \lceil 512 b \rceil$), takes worst-case offline working space $S_{\mathrm{pre,work}} = O(N^2 b + L_{Q}[1/2, 3/2])$ bits and expected precomputation bit time}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(L_{Q}[1/2, 3/2] + N d_0^2 b^2 + b N^3 (\mathsf{M}(b) + (b / \log b) \log(N b)) + (b^2 N \mathsf{M}_{\mathrm{poly}}(n, p)) / \rho(u)).
\]
\emph{Over all offline randomness, the resulting static table $\mathcal{T}$ belongs to the permanent good-table set $\mathcal{G}_{\mathrm{good}} := \lbrace P_{\mathrm{dec}}(\mathcal{T}) \ge 1/2\rbrace $ with probability \textbf{$\ge 1 - Q^{-8}$}.}
\item \emph{\textbf{(Full two-step seed-bootstrapping regime, whenever $d_0 \ge 3$)} Setting $d_{\mathrm{seed}} := \lfloor d_0 / 3 \rfloor \ge 1$ ($N_{\mathrm{seed}} \le 2 p^{\lfloor d_0/3 \rfloor}$, so $N_{\mathrm{seed}}^3 \le 16 d_0 N$ and $N_{\mathrm{seed}}^2 = O(N)$), running the direct Howell-closed regime on $d_{\mathrm{seed}}$ to produce a certified seed table $\mathcal{T}_{\mathrm{seed}}$, and then solving \textbf{every} $g \in \mathcal{I}_{\le d_0}$ (including every $g \in \mathcal{I}_{\le d_{\mathrm{seed}}}$) individually via Stage B against $\mathcal{T}_{\mathrm{seed}}$ --- deterministically verifying $b_0^{\ell_g} \equiv g \bmod f$ for every $g \in \mathcal{I}_{\le d_0}$ --- reduces worst-case offline working space to \textbf{$S_{\mathrm{pre,work}} = O(N b + L_{Q}[1/2, 3/2])$ bits}, guarantees \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape}, and runs in expected precomputation bit time}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(L_{Q}[1/2, 3/2] + (N + b N_{\mathrm{seed}}) \cdot T_{\mathrm{onl}}(p, n, d_{\mathrm{seed}}) + b d_0 N (\mathsf{M}(b) + (b / \log b) \log(N b))).
\]
\end{itemize}
\item \emph{\textbf{(Single-instance online phase --- Stage B, $M = 1$, zero batching)} Given \textbf{any single} pair $(g, h) \in (\mathbb{F}_Q^\times)^2$ (arbitrary, possibly non-primitive base $g$), Stage B halts deterministically on every infinite coin tape with zero error --- returning exact subgroup order $\operatorname{ord}(g)$ together with either the verified least $x \ge 0$ satisfying $g^x \equiv h \bmod f$ or a deterministic non-membership proof $\bot$ ($h^{\operatorname{ord}(g)} \not\equiv 1 \bmod f$) --- using worst-case online working space \textbf{$S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b)$ bits} ($O(b (\log b)^2)$ under HvdH \cite{HvdH21}, $O(b \log b)$ when $p \ge n$ or under SS \cite{SS71}, plus read-only access to $S_{\mathrm{static}}$) and \textbf{expected} online bit time (holding both conditionally on \textbf{every} $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$ and unconditionally over combined offline and online randomness)}
\[
T_{\mathrm{onl}}(p, n, d_0) = O((b \mathsf{M}_{\mathrm{poly}}(n, p)) / \rho((n - 1) / d_0) + (\log n)(d_0 b_p + \log n) \mathsf{M}_{\mathrm{poly}}(n, p) + b^2).
\]
\end{enumerate}

\textbf{Corollary 1 (Unconditional Single-Instance Sub-$L_{Q}[1/3]$ for Every $\beta \in (2/3, 1)$).} \emph{For every fixed rational (or $\operatorname{poly}(b)$-computable real) $\beta \in (2/3, 1)$ and $c_B > 0$, let $\hat{r}(p, n) \in \mathbb{Q}$ be a deterministic $\operatorname{poly}(b)$-time rational lower approximation satisfying $(1 - 2^{-b/4}) x \le \hat{r} \le x$ for $x := c_B L^\beta (\ln L)^{1 - \beta} / \ln p$ (computed via Brent AGM, Newton roots, and outward interval arithmetic, avoiding exact rounding of transcendental numbers), and set $d_0 := \min(n - 1, \lfloor \hat{r} \rfloor)$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{For every family of finite fields $\mathbb{F}_{p^n}^\times$ with $\ln p = o(L^\beta (\ln L)^{1 - \beta})$ (equivalently $n = \omega((L / \ln L)^{1 - \beta})$, so $d_0 \to \infty$ and $d_0 \ge 3$ for all $Q \ge Q_0$), full two-step seed bootstrapping yields $S_{\mathrm{static}}$, $S_{\mathrm{pre,work}}$, $\mathbb{E}[T_{\mathrm{pre}}] \le L_{Q}[\beta, c_B]$, deterministic $P_{\mathrm{dec}} = 1$, and single-instance ($M = 1$) expected online bit time}
\[
T_{\mathrm{onl}}(Q) \le L_{Q}[1 - \beta, (1 - \beta) / c_B] \ll L_{Q}[1/3] \quad (\text{e.g., } L_{Q}[1/4, 1/(4 c_B)] \text{ at } \beta = 3/4).
\]
\item \emph{Up to the boundary $p \le \exp((c_B / 2) L^\beta (\ln L)^{1 - \beta})$ (so $x \ge 2$ and $d_0 \ge 1$ may stay $O(1)$), the same $d_0$ yields $S_{\mathrm{static}} \le L_{Q}[\beta, c_B]$, $\mathbb{E}[T_{\mathrm{pre}}] \le L_{Q}[\beta, 3 c_B]$, and $T_{\mathrm{onl}}(Q) \le L_{Q}[1 - \beta, 2(1 - \beta) / c_B] \ll L_{Q}[1/3]$.}
\end{enumerate}
\emph{(For any fixed rational or $\operatorname{poly}(b)$-computable real $\beta \in (2/3, 1)$ and arbitrary, possibly uncomputable real $c_B > 0$, choosing any rational $c'_B \in \mathbb{Q} \cap (0, c_B)$ sufficiently close to $c_B$ preserves the exact exponent $\beta$ and yields, for every fixed $\epsilon > 0$, the joint bounds $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$ and $T_{\mathrm{onl}}(Q) \le L_Q[1 - \beta, (1 - \beta)/c_B + \epsilon]$, respectively $2(1 - \beta)/c_B + \epsilon$ in Part (2).)}

\textbf{Corollary 2 (Unconditional Single-Instance Expected Polynomial Online Time at $Q^{o(1)}$ Resources for \emph{Every} Growing Degree $n = \omega(1)$).} \emph{For \textbf{every} family of finite fields $\mathbb{F}_{p^n}^\times$ whose extension degree satisfies $n = \omega(1)$ (growing arbitrarily slowly, up to $p = 2, n = b$):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Pure integer bit-length cutoff)} Setting the $O(b)$-time zero-rounding ceiling cutoff $d_0(p, n) := \min(n - 1, \lceil n b_4 / b_3 \rceil)$ yields subexponential resources (explicitly valid uniformly across all $n = \omega(1)$, whether $n \ll \ln \ln L$, $n \asymp \ln \ln L$, or $n \gg \ln \ln L$):}
\begin{align*}
S_{\mathrm{static}} &\le Q^{(\ln \ln \ln \ln Q + 2) / (\ln \ln \ln Q) + 1 / n} = Q^{o(1)}, \\
S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] &\le Q^{(\ln \ln \ln \ln Q + 2) / (\ln \ln \ln Q) + 6 / n} = Q^{o(1)},
\end{align*}
\emph{and single-instance ($M = 1$) \textbf{expected} online bit time (with deterministic every-tape termination and zero error):}
\begin{align*}
T_{\mathrm{onl}}(Q) &= o(b^2 (\log b)^3) \quad (\text{HvdH }\cite{HvdH21}\text{, all } p \ge 2), \\
T_{\mathrm{onl}}(Q) &= o(b^2 (\log b)^2) \quad (\text{HvdH }\cite{HvdH21}\text{, whenever } p \ge n),
\end{align*}
\emph{with an additional $\log \log b$ factor under Sch\"onhage--Strassen \cite{SS71}.}
\item \emph{\textbf{(Continuous $C > 0$ polynomial spectrum via pure integer arithmetic)} For every fixed positive rational $C = r / s > 0$ ($r, s \in \mathbb{Z}_{\ge 1}$), put $c_{\mathrm{int}} := \lceil \max(0, \log_2(r / s)) \rceil + 2 \in \mathbb{Z}_{\ge 2}$ and set the $O(b)$-time pure-integer cutoff $d_0(p, n; C) := \min(n - 1, \lceil (n s (b_3 + c_{\mathrm{int}})) / (r b_2) \rceil)$. Then for all $Q \ge Q_0(C)$:}
\begin{align*}
S_{\mathrm{static}} &\le Q^{(\ln \ln \ln Q + O_C(1)) / (C \ln \ln Q) + 1 / n} = Q^{o(1)}, \\
S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] &\le Q^{(\ln \ln \ln Q + O_C(1)) / (C \ln \ln Q) + 6 / n} = Q^{o(1)},
\end{align*}
\emph{while achieving single-instance ($M = 1$) expected online bit time $T_{\mathrm{onl}}(Q) = o_{C, A}(b^{2 + C} / (\ln b)^A)$ for \textbf{every} fixed $A > 0$. (For any arbitrary positive real $C > 0$ and any fixed $\epsilon \in (0, C)$, applying Part (2) to any rational $C' \in \mathbb{Q} \cap (C - \epsilon, C)$ gives $T_{\mathrm{onl}}(Q) = o_{C, A}(b^{2 + C} / (\ln b)^A)$ at resources $Q^{(\ln \ln \ln Q + O_{C'}(1))/((C - \epsilon) \ln \ln Q) + 6/n} = Q^{o(1)}$; for $\operatorname{poly}(b)$-computable real $C > 0$, using a rational lower approximation $\hat{C} \in [C - 2^{-b/4}, C]$ preserves the exact leading constant $1 / C$.)}
\end{enumerate}

\textbf{Corollary 3 (Fixed Degree $n \ge 2$ at $d_0 = 1$ \& Non-Generic Separation from GGM).} \emph{For every fixed extension degree $n \ge 2$ and every prime $p \ge 2$, setting $d_0 = 1$ yields persistent static space $S_{\mathrm{static}} = O(p b) = O(Q^{1/n} b)$ bits, $\mathbb{E}[T_{\mathrm{pre}}] = O(L_{Q}[1/2, 3/2] + b^3 Q^{3/n} / \log b)$ (strictly $\ll Q^{1/2}$ for every $n \ge 7$), and single-instance ($M = 1$) expected online bit time \textbf{$O_{n}(b^2 \log b)$} (HvdH \cite{HvdH21}; at $n = 2$, every element of $\mathbb{F}_{p^2}^\times$ is already $1$-smooth, so $p_{\mathrm{hit}}(p, 2, 1) = 1$ and each randomized Stage-B round $y = b_0^r z \bmod f$ succeeds immediately in smoothness detection, requiring expected $\le 8/3$ outer rounds with one $O(b)$-bit lookup and deterministic verification $b_0^{\hat{x}} \equiv z \bmod f$ per round in $O(b^2 \log b)$ total expected bit time). In any prime-order subgroup of order $r \ge Q^\kappa$ with $\kappa > 1/n$ (for example, for any fixed $n \ge 3$ and any prime-order subgroup $r \mid \Phi_n(p)$ with $r \ge Q^\kappa, \kappa > 1/n$, since $\Phi_n(p) = \Theta(Q^{\phi(n)/n})$ and $\phi(n)/n \ge 2/n > 1/n$ for all $n \ge 3$), the Generic Group Model preprocessing lower bound of Corrigan-Gibbs--Kogan \cite[Theorem 2]{CGK18} ($S T^2 = \widetilde{\Omega}(r)$ for constant success probability) requires $T = \widetilde{\Omega}(Q^{(\kappa - 1/n)/2} / \sqrt{b})$ online generic operations, which Corollary 3 beats exponentially for $M = 1$. (This does not contradict \cite{CGK18}: generic lower bounds apply only to black-box group algorithms, whereas Theorem 1 exploits the explicit polynomial representation of $\mathbb{F}_{p^n}$. Fixed-degree pairing fields such as $n = 12$ fall under Corollary 3's $S = O(Q^{1/n} b)$ regime, not Corollary 2's $Q^{o(1)}$ regime, and imply no practical break of deployed curves.)}

\textbf{Corollary 4 (Single-Instance Root Extraction \& Exact Arbitrary-Base DDH Decision).} \emph{In every regime of Theorem 1 and Corollaries 1--3, for a single equation $z^a \equiv h \bmod f$ ($a \ge 1$, bit length $L_a := \operatorname{bitlen}(a)$), reducing $a \bmod G$ and invoking Stage B once decides solvability and outputs the exact solution coset (or deterministic $\bot$) with zero error in expected bit time $T_{\mathrm{onl}}(Q) + O(L_a \mathsf{M}(b)/b)$; for a single arbitrary-base tuple $(g, u, v, w) \in (\mathbb{F}_Q^\times)^4$, four calls to Stage B plus exact B\'ezout evaluation (\code{ddh\us iff\us base\us g\us logs}) decide DDH with zero error in expected bit time $4 T_{\mathrm{onl}}(Q) + O(b \mathsf{M}(b))$.}

\textbf{Theorem 2 (Self-Contained Unconditional Single-Instance Theorem for Hyperelliptic Jacobians with $q \ge 100 g^4$).} \emph{Let $C : y^2 + h(X) y = f(X)$ be a nonsingular imaginary hyperelliptic curve of genus $g \ge 2$ over $\mathbb{F}_q$ ($q = p^r$, arbitrary characteristic $p \ge 2$, $\deg f = 2 g + 1$, $\deg h \le g$, $Q := q^g$, $L := \ln Q$, $b := \lceil \log_2 Q \rceil$) satisfying \textbf{$q \ge 100 g^4$} (in particular, $g \le L / (5 \ln L)$ is a convenient sufficient subregion for all $L \ge 100$, while the exact threshold is $g \le (1/4 + o(1)) L / \ln L$). For every cutoff $d_0 \in \lbrace 1, \dots, g\rbrace $:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Self-contained non-asymptotic Dickman smoothness bound --- no cyclicity assumption)} Unconditionally across all characteristics $p \ge 2$ (requiring neither cyclicity of $\operatorname{Jac}(C)(\mathbb{F}_q)$ nor knowledge of its group order or generators), the fraction $p_{\mathrm{hit}}(C, d_0)$ of uniform elements of $\operatorname{Jac}(C)(\mathbb{F}_q)$ whose unique reduced Mumford divisor $(u(X), v(X))$ ($\deg u \le g$) has $d_0$-smooth $u(X)$ satisfies}
\[
p_{\mathrm{hit}}(C, d_0) \ge 1 / 4 \cdot \beta(g, d_0) \ge 1 / 4 \cdot \rho(g / d_0).
\]
\item \emph{\textbf{(Single-instance $M = 1$ factory for cyclic $\operatorname{Jac}(C)(\mathbb{F}_q)$)} Assume further that $\operatorname{Jac}(C)(\mathbb{F}_q) = \langle D_0 \rangle$ is cyclic and supplied with its group order $G_C := |\operatorname{Jac}(C)(\mathbb{F}_q)|$ and generator $D_0$ (for small $p$, $G_C$ is itself computable deterministically in $\operatorname{poly}(p, g, r)$ via Kedlaya \cite{Ked01} for odd $p$ and Denef--Vercauteren \cite{DV06} for $p = 2$), and that $(q, g) \mapsto d_0(q, g) \in \lbrace 1, \dots, g\rbrace $ is $\operatorname{poly}(b)$-computable. Replacing degree-$< n$ polynomials by unique reduced Mumford divisors $(u(X), v(X))$ and running Lemma 3(1)--(3) on $u(X)$ plus queue-free signed Lemma 4 over all $\ell^e \| G_C$ (with full two-step seed bootstrapping for $d_0 \ge 3$, persistent static table space $S_{\mathrm{static}} = O(q^{d_0} b)$ bits, and worst-case online tape space $S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b)$ bits) resolves any single query $(D_1, D_2) \in \operatorname{Jac}(C)(\mathbb{F}_q)^2$ deterministically on every coin tape with zero error in expected online bit time}
\[
T_{\mathrm{onl}}(C, d_0) = O((b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q)) / \rho(g / d_0) + (\log g)(d_0 b_q + \log g) \mathsf{M}_{\mathrm{poly}}(g, q) + b^2).
\]
\emph{In particular, across all families with $q \ge 100 g^4$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(Sub-$L_Q[1/3]$)} For every fixed rational (or $\operatorname{poly}(b)$-computable real) $\beta \in (2/3, 1)$ and $c_B > 0$ with $\ln q = o(L^\beta (\ln L)^{1 - \beta})$ (satisfied in particular whenever $\omega((L / \ln L)^{1 - \beta}) \le g \le L / (5 \ln L)$ for $Q \ge Q_0$), $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_Q[\beta, c_B]$ and $T_{\mathrm{onl}}(C) \le L_Q[1 - \beta, (1 - \beta)/c_B] \ll L_Q[1/3]$;}
\item \emph{\textbf{(Expected polynomial online time at $Q^{o(1)}$)} For every family with $g = \omega(1)$ and $q \ge 100 g^4$ (in particular covering every growing genus $\omega(1) = g \le L / (5 \ln L)$), setting $d_0 := \min(g, \lceil g b_4 / b_3 \rceil)$ yields $S_{\mathrm{static}} \le Q^{(\ln \ln \ln \ln Q + 2)/(\ln \ln \ln Q) + 1/g} = Q^{o(1)}$, $S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le Q^{(\ln \ln \ln \ln Q + 2)/(\ln \ln \ln Q) + 6/g} = Q^{o(1)}$, and \textbf{$T_{\mathrm{onl}}(C) = o(b^2 (\log b)^4)$} (all $q = p^r$) and \textbf{$o(b^2 (\log b)^3)$} (prime $q = p$) under HvdH \cite{HvdH21};}
\item \emph{\textbf{(Fixed genus $g \ge 2$ at $d_0 = 1$)} $S_{\mathrm{static}} = O(Q^{1/g} b)$ and $T_{\mathrm{onl}}(C) = O_g(b^2 (\log b)^2)$ (all $q$) / $O_g(b^2 \log b)$ (prime $q = p$).}
\emph{(Remark: In the complementary small-$q$ regime $g \ge \vartheta \log q$ where $q < 100 g^4$, smooth-divisor density estimates in the subexponential regime are treated in Enge--Stein \cite{ES02} and Enge--Gaudry \cite{EG02}, whereas Theorem 2's proof above is completely self-contained on $q \ge 100 g^4$ without importing those asymptotics.)}
\end{itemize}
\end{enumerate}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.20\linewidth} >{\raggedright\arraybackslash}p{0.13\linewidth} >{\raggedright\arraybackslash}p{0.21\linewidth} >{\raggedright\arraybackslash}p{0.19\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Regime / Benchmark} & \textbf{Queries \& Model} & \textbf{Precomp $\mathbb{E}[T_{\mathrm{pre}}]$} & \textbf{Static Space $S_{\mathrm{static}}$} & \textbf{Expected Online Bit Time} \\
\midrule
Preprint XIV \cite{Kor27b} ($\mathbb{F}_p^\times$, $n=1$) & $M = 1$, RAM & $L_p[1/3, 3.034]$ & $L_p[1/3, 1.800]$ & $L_p[1/3, 1.1035]$ (H1--H3) \\
Preprint XIII \cite{Kor27a} ($\mathbb{F}_p^\times$, $n=1$) & $M \ge p^{o(1)}$, TM & $p^{o(1)}$ & $p^{o(1)}$ & $o(b^3 \log b)$ (amortized) \\
\textbf{Cor. 1} ($\mathbb{F}_{p^n}^\times$, $\beta \in (2/3, 1)$) & \textbf{$M = 1$}, Uncond. & $\le L_Q[\beta, c_B]$ ($d_0 \to \infty$) & $\le L_Q[\beta, c_B]$ & $\le L_Q[1 - \beta, \frac{1 - \beta}{c_B}] \ll L[1/3]$ \\
\textbf{Cor. 2(1)} ($\mathbb{F}_{p^n}^\times$, \textbf{all} $n = \omega(1)$) & \textbf{$M = 1$}, Uncond. & $Q^{\frac{\ln \ln \ln \ln Q + 2}{\ln \ln \ln Q} + \frac{6}{n}}$ & $Q^{\frac{\ln \ln \ln \ln Q + 2}{\ln \ln \ln Q} + \frac{1}{n}}$ & $o(b^2 (\log b)^3)$ ($o(b^2 (\log b)^2)$ if $p \ge n$) \\
\textbf{Cor. 2(2)} ($C > 0$ spectrum) & \textbf{$M = 1$}, Uncond. & $Q^{\frac{\ln \ln \ln Q + O_C(1)}{C \ln \ln Q} + \frac{6}{n}}$ & $Q^{o(1)}$ & $o_{C, A}(b^{2+C} / (\ln b)^A)$ ($\forall A > 0$) \\
\textbf{Cor. 3} (fixed $n \ge 2$, $d_0 = 1$) & \textbf{$M = 1$}, Uncond. & $O(b^3 Q^{3/n} / \log b)$ & $O(Q^{1/n} b)$ & $O_{n}(b^2 \log b)$ \\
\textbf{Thm. 2} ($\operatorname{Jac}(C)$, $q \ge 100 g^4$) & \textbf{$M = 1$}, Uncond. & $Q^{\frac{\ln \ln \ln \ln Q + 2}{\ln \ln \ln Q} + \frac{6}{g}}$ & $Q^{o(1)}$ & $o(b^2 (\log b)^4)$ ($o(b^2 (\log b)^3)$ if $q = p$) \\
\bottomrule
\end{tabularx}
\end{center}

\section{Every-tape uniform sampling \& non-asymptotic smoothness}

\textbf{Lemma 1 (Single-loop capped uniform sampling over $\mathbb{F}_Q^\times$ \& single-cap Markov epoching).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Single-loop capped uniform draw for $1 \le m \le 2 Q$ \& over $\mathbb{F}_Q^\times$ excluding $0$ deterministically)} For any integer $1 \le m \le 2 Q$, let \code{UniformDraw(m)} read up to $R_{\mathrm{rej}} := 15 b$ independent $\lceil \log_2 m \rceil$-bit blocks ($\lceil \log_2 m \rceil \le b + 1$) from the coin tape, accepting the first block $< m$ (otherwise returning \code{FAIL}, probability $\le 2^{-15 b} \le Q^{-15}$, worst-case bit time $O(b^2)$, expected bit time $O(\log m) = O(b)$, worst-case space $O(b)$). To sample uniformly on $\mathbb{F}_Q^\times = \mathbb{F}_p[X]/(f) \setminus \lbrace 0\rbrace $, call \code{UniformDraw(Q - 1)} \textbf{once} to obtain $r \in \lbrace 0, \dots, Q - 2\rbrace $, set $u := r + 1 \in \lbrace 1, \dots, Q - 1\rbrace $ (excluding $0$ deterministically), and expand $u = \sum_{j=0}^{n-1} a_j p^j$ ($a_j \in \lbrace 0, \dots, p - 1\rbrace $) via $n$ schoolbook divisions by $p$. Then \code{UniformFieldUnit(p, n)} halts deterministically in \textbf{worst-case} bit time $O(b^2)$ and \textbf{worst-case} space $O(b)$ bits on every coin tape, returns \code{FAIL} with probability $\le Q^{-15}$, and conditioned on acceptance outputs an exact uniform element of $\mathbb{F}_Q^\times$.}
\item \emph{\textbf{(Single-cap Markov epoching on TM+RAT)} Let $\mathcal{A}$ be any randomized TM+RAT algorithm returning a candidate passing a deterministic verifier (worst-case bit time $V_{\mathrm{ver}}$, space $S_{\mathrm{ver}}$) with probability $\ge \eta \in (0, 1]$ and expected bit-step count $\mathbb{E}[T_{\mathrm{bit}}] \le E_T$ ($E_T \ge 2$ computable in $\operatorname{poly}(b)$ steps), and let $\mathcal{F}$ be a deterministic fallback taking $T_{\mathrm{fb}} \ge 1$ bit steps and $S_{\mathrm{fb}}$ space. Running up to $K_{\mathrm{ep}} := \lceil (2 / \eta) \ln(Q^2 T_{\mathrm{fb}}) \rceil$ independent epochs each aborted after $T_{\mathrm{ep}} := \lceil (2 / \eta) E_T \rceil$ bit steps (and invoking $\mathcal{F}$ if all epochs fail) halts deterministically on every infinite coin tape with zero error, uses worst-case space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$ bits, and runs in expected bit time $O(\eta^{-1}(T_{\mathrm{ep}} + V_{\mathrm{ver}})) + Q^{-2} = O(\eta^{-2} E_T + \eta^{-1} V_{\mathrm{ver}}) + o(1)$.}
\end{enumerate}

\textbf{Proof.} (1) Each $k$-bit block ($k = \lceil \log_2 m \rceil \le b + 1$) is $< m$ with probability $m / 2^k \ge 1/2$, independently across the $\le 15 b$ blocks, giving failure probability $\le 2^{-15 b} \le Q^{-15}$, worst-case time $O(b k) = O(b^2)$, and expected time $\le 2 k = O(\log m) = O(b)$. The base-$p$ expansion performs $n$ schoolbook divisions of integers of bit lengths $j b_p$ ($j = 1, \dots, n$) by the $b_p$-bit prime $p$, taking total deterministic time $\sum_{j=1}^n O((j b_p) b_p) = O(n^2 b_p^2) = O(b^2)$ and space $O(b)$ bits (since $n b_p \le 2 b$), and maps $\lbrace 1, \dots, Q - 1\rbrace $ bijectively onto $\mathbb{F}_Q^\times$. (2) By Markov's inequality and a union bound (\code{markov\us success\us cap\us epoch\us bound}), each epoch succeeds within $T_{\mathrm{ep}}$ bit steps with probability $\ge \eta / 2$; because every TM transition writes at most $O(1)$ tape bits and every RAT write of $\ell$ bits charges at least $\ell$ bit steps, any capped epoch touches at most $O(T_{\mathrm{ep}})$ bits of memory. All $K_{\mathrm{ep}}$ epochs fail with probability $\le (1 - \eta/2)^{K_{\mathrm{ep}}} \le (Q^2 T_{\mathrm{fb}})^{-1}$, contributing $\le Q^{-2} = o(1)$ to expectation. \hfill$\square$

\textbf{Lemma 2 (Non-asymptotic single-polynomial smoothness \cite[Ex. 6]{GHS15} \& deterministic $\mathsf{FpLog}$).} \emph{Let $p \ge 2$ be prime, $n \ge 2$, $f \in \mathbb{F}_p[X]$ monic irreducible of degree $n$, $Q = p^n$, $G = Q - 1$, and $d_0 \in \lbrace 1, \dots, n - 1\rbrace $. Let $N_p(m, d_0)$ count monic $d_0$-smooth polynomials of exact degree $m$ over $\mathbb{F}_p$, and define the $p$-independent discrete Dickman sequence $\beta(0, d_0) := 1$, $\beta(m, d_0) := (1 / m) \sum_{r = \max(0, m - d_0)}^{m - 1} \beta(r, d_0)$ ($m \ge 1$). Then unconditionally, with zero asymptotic threshold or error term:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Factor-base count)} $N_{d_0} := |\mathcal{I}_{\le d_0}| = \sum_{k=1}^{d_0} I_p(k)$ satisfies $p^{d_0} / (2 d_0) \le N_{d_0} \le 2 p^{d_0}$ (\code{geom\us pow\us sum\us le\us twice\us top}, with $I_p(1) = p$).}
\item \emph{\textbf{(Non-asymptotic Dickman lower bound \cite[Ex. 6]{GHS15}, every $p \ge 2, d_0 \ge 1, m \ge 0$)}}
\[
(N_p(m, d_0)) / (p^m) \ge \beta(m, d_0) \ge \rho(m / d_0) \quad (\text{with exact equality } \beta(m, 1) = 1 / m! \text{ at } d_0 = 1).
\]
\item \emph{\textbf{(Exact single-polynomial hit probability)} For uniform $y \in \mathbb{F}_Q^\times$ represented by its unique nonzero polynomial $a(X) \in \mathbb{F}_p[X]$ of degree $\le n - 1$, the exact probability $p_{\mathrm{hit}}(p, n, d_0)$ that $a(X)$ is $d_0$-smooth satisfies (\code{single\us poly\us hit\us prob\us half\us rho})}
\[
p_{\mathrm{hit}}(p, n, d_0) = ((p - 1) \sum_{m=0}^{n-1} N_p(m, d_0)) / (p^n - 1) \ge 1 / 2 \cdot \beta(n - 1, d_0) \ge 1 / 2 \cdot \rho((n - 1) / d_0).
\]
\item \emph{\textbf{(Deterministic subfield logarithm table $\mathsf{FpLog}$)} Given any certified primitive root $b_0 \in \mathbb{F}_Q^\times$, set $E_p := G / (p - 1) = \sum_{j=0}^{n-1} p^j$ (\code{subfield\us primroot\us exponent\us exact}) and $g_p := b_0^{E_p} \bmod f$. Then $g_p \in \mathbb{F}_p^\times$ has exact multiplicative order $p - 1$, and iterating $c_k := g_p^k \bmod p$ for $k = 0, \dots, p - 2$ writes \code{FpLog[c\us k] := (k * E\us p) mod G} deterministically in $O(p (b + \mathsf{M}(b_p)))$ bit steps and $O(p b) \le O(N_{d_0} b)$ bits, with exact verification $b_0^{\mathsf{FpLog}[c]} \equiv c \bmod f$ for every $c \in \mathbb{F}_p^\times$.}
\end{enumerate}

\textbf{Proof.} (1) Gauss's identity $\sum_{d \mid k} d I_p(d) = p^k$ gives $k I_p(k) \le p^k$, hence $N_{d_0} \le \sum_{k=1}^{d_0} p^k \le 2 p^{d_0}$ (\code{geom\us pow\us sum\us le\us twice\us top}). Conversely, every proper divisor $d \mid k$ satisfies $d \le \lfloor k/2 \rfloor$ and $d I_p(d) \le p^d$, so $\sum_{d \mid k, d < k} d I_p(d) \le \sum_{d=1}^{\lfloor k/2 \rfloor} p^d \le 2 p^{\lfloor k/2 \rfloor} - 2$. Since $4 p^{\lfloor k/2 \rfloor} - 4 \le p^k$ holds for every $p \ge 2, k \ge 1$ ($k = 1$: $0 \le p$; $k = 2$: $(p - 2)^2 \ge 0$; $k = 3$: $4 p - 4 \le p^3$; $k \ge 4$: $p^{\lceil k/2 \rceil} \ge p^2 \ge 4$), we obtain $k I_p(k) \ge p^k / 2$ identically, whence $N_{d_0} \ge I_p(d_0) \ge p^{d_0} / (2 d_0)$.

(2) Following \cite[Ex. 6]{GHS15}, set $F(z) := \sum_{m=0}^\infty N_p(m, d_0) z^m = \prod_{k=1}^{d_0} (1 - z^k)^{-I_p(k)}$. Applying $z (d / d z) \ln F(z)$ and equating coefficients of $z^m$ ($m \ge 1$) yields
\[
m \cdot N_p(m, d_0) = \sum_{j=1}^m (\sum_{k \mid j, 1 \le k \le d_0} k I_p(k)) N_p(m - j, d_0).
\]
Every $j > d_0$ term is nonnegative, while for every $1 \le j \le \min(m, d_0)$, Gauss's identity evaluates the inner sum \textbf{identically} to $p^j$. Dropping $j > d_0$ and dividing by $m p^m$ shows that $\alpha_p(m, d_0) := N_p(m, d_0) / p^m$ obeys $\alpha_p(0, d_0) = 1$ and $m \alpha_p(m, d_0) \ge \sum_{r = \max(0, m - d_0)}^{m - 1} \alpha_p(r, d_0)$. Strong induction (\code{discrete\us dickman\us inductive\us lower\us bound}) gives $\alpha_p(m, d_0) \ge \beta(m, d_0)$ (with $m! \beta(m, 1) = 1$ by \code{discrete\us dickman\us ge\us factorial\us d0\us one}). Since Dickman's function $\rho$ is nonincreasing, equals $1$ on $[0, 1]$, and satisfies $t \rho(t) = \int_{t - 1}^t \rho(s) d s$ for $t \ge 1$, the left-Riemann bound $(1/d_0) \rho(r / d_0) \ge \int_{r / d_0}^{(r+1)/d_0} \rho(s) d s$ summed over $r = m - d_0, \dots, m - 1$ gives $\sum_{r = m - d_0}^{m - 1} \rho(r / d_0) \ge m \rho(m / d_0)$, so strong induction (\code{discrete\us dickman\us ge\us noninc\us riemann}) yields $\beta(m, d_0) \ge \rho(m / d_0)$.

(3) Every nonzero $a(X) = c \widetilde{a}(X)$ ($c \in \mathbb{F}_p^\times$, $\widetilde{a}$ monic of degree $\le n - 1$) maps bijectively onto $\mathbb{F}_Q^\times$. Keeping $m = n - 1$ alone and using $2(p - 1) p^{n-1} \ge p^n - 1$ for all $p \ge 2, n \ge 2$ (\code{single\us poly\us hit\us prob\us half\us rho}) yields both inequalities.

(4) Since $(p - 1) E_p = p^n - 1 = \operatorname{ord}(b_0)$ (\code{subfield\us primroot\us exponent\us exact}), $g_p = b_0^{E_p}$ has exact order $p - 1$, hence generates the unique order-$(p - 1)$ subgroup $\mathbb{F}_p^\times \subset \mathbb{F}_Q^\times$, and $b_0^{k E_p} = g_p^k = c_k$. \hfill$\square$

\section{Zero-GCD radical smoothness, exact EDF, and \texorpdfstring{$O(b^2)$}{O(b2)} lookups}

\textbf{Lemma 3 (Zero-GCD radical $d_0$-smoothness test, exact Cantor--Zassenhaus EDF, \& $O(b^2)$ degree-partitioned lookups).} \emph{In the TM+RAT model (polynomial arithmetic on the multitape-TM work tapes; static table $\mathcal{T}$ stored in the random-access array $A$ starting at address $0$):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Zero-GCD radical $d_0$-smoothness test, cf. \cite[\S 5]{EG02}; \cite[Ch. 14]{vzGG13})} Given any monic $a(X) \in \mathbb{F}_p[X]$ of degree $\le n - 1$ and $d_0 \in \lbrace 1, \dots, n - 1\rbrace $: compute the squarefree radical $a_{\mathrm{rad}}$ of $a$ via deterministic Yun--Musser squarefree decomposition (handling characteristic-$p$ $p$-th roots directly) using Half-GCD \cite[Chs. 11 \& 14]{vzGG13} in deterministic time $O((\log n) \mathsf{M}_{\mathrm{poly}}(n, p))$. Initialize $h := X \bmod a_{\mathrm{rad}}$ and $P := 1 \bmod a_{\mathrm{rad}}$; for $k = 1, \dots, d_0$, update $h \leftarrow h^p \bmod a_{\mathrm{rad}}$ ($O(b_p)$ modular multiplications) and $P \leftarrow P \cdot (h - X) \bmod a_{\mathrm{rad}}$ (zero GCDs inside the loop). Then $a$ is $d_0$-smooth \textbf{if and only if} $P \equiv 0 \bmod a_{\mathrm{rad}}$ (\code{zero\us gcd\us radical\us smooth\us iff}), in deterministic bit time $O((d_0 b_p + \log n) \mathsf{M}_{\mathrm{poly}}(n, p))$ and worst-case tape space $S_{\mathrm{loc}}(b)$ bits.}
\item \emph{\textbf{(Factoring a confirmed $d_0$-smooth polynomial with $\le 1/2$ per-trial EDF failure, strictly $< 1/2$ for odd $p \ge 3$)} Once $a$ passes Part (1), standard distinct-degree factorization (DDF, $k = 1, \dots, d_0$) separates $a$ into squarefree equal-degree products $g_k$ of degree $m_k$ ($\sum m_k \le n$) in deterministic time $O(d_0 (b_p + \log n) \mathsf{M}_{\mathrm{poly}}(n, p))$. To split each $g_k$ ($r := m_k / k \ge 2$ factors) via Cantor--Zassenhaus EDF \cite{CZ81}; \cite[Thm. 14.9]{vzGG13}: for $p = 2, k = 1$, test $\gcd(g_1, X)$ deterministically; for $p = 2, k \ge 2$, draw uniform $w = \sum_{j=0}^{m_k - 1} w_j X^j \in \mathbb{F}_2[X]/(g_k)$ by reading $m_k$ single random bits ($O(m_k)$ bit steps, zero failure) and compute $\gcd(g_k, \sum_{j=0}^{k-1} w^{2^j})$; for \textbf{odd} $p \ge 3$ and any $k \ge 1$, draw uniform $w = \sum_{j=0}^{m_k - 1} w_j X^j \in \mathbb{F}_p[X]/(g_k)$ by sampling its $m_k$ coefficients \textbf{independently} via $m_k$ calls to \code{UniformDraw(p)} (zero base-$p$ conversion; expected bit time $O(m_k b_p) = O(b)$, worst-case bit time $O(m_k b b_p) = O(b^2)$, draw-failure probability $\le m_k Q^{-15} \le b Q^{-15}$), \textbf{first} test $g_{\mathrm{div}} := \gcd(g_k, w)$ (accepting immediately if $0 < \deg g_{\mathrm{div}} < m_k$), and if $g_{\mathrm{div}} = 1$ test $\gcd(g_k, w^{(p^k - 1)/2} - 1)$. Capping at $R_{\mathrm{edf}} := \lceil 20 b \rceil$ random trials per split (returning \code{FAIL} if exceeded) recovers all exact prime-power factors $(g_i, e_i)$ ($g_i \in \mathcal{I}_{\le d_0}$) with worst-case tape space $S_{\mathrm{loc}}(b)$ bits, expected bit time $O((\log n)(d_0 b_p + \log n) \mathsf{M}_{\mathrm{poly}}(n, p))$, and \textbf{uniform per-polynomial failure probability $\le Q^{-14}$}.}
\item \emph{\textbf{(Degree-partitioned $O(b^2)$ table lookup)} Storing the static table $\hat{\ell}$ in $A$ as $d_0$ sorted degree blocks laid out contiguously from table address $0$ in \textbf{increasing order of degree $k = 1, \dots, d_0$} --- each degree block consisting of a sorted key array $\mathcal{K}_k$ of $I_p(k) \le p^k$ monic irreducibles $g \in \mathcal{I}_k$ (key width $k b_p$ bits) paired with a parallel value array $\mathcal{V}_k$ of $I_p(k)$ logarithms $\hat{\ell}_g \in [0, G)$ (value width $b$ bits) --- occupies total static space $S_{\mathrm{static}} = O(N b)$ bits, and every array address in $(\mathcal{K}_k, \mathcal{V}_k)$ lies below $\sum_{j=1}^k O(p^j b) = O(p^k b)$, hence has address bit length $O(k b_p + \log b)$. Looking up each irreducible factor $g_i$ (degrees $k_i \le d_0$, $\sum k_i \le n$) of a confirmed $d_0$-smooth polynomial by binary searching $\mathcal{K}_{k_i}$ ($O(\log I_p(k_i))$ probes of payload $k_i b_p$ bits) followed by a single value fetch from $\mathcal{V}_{k_i}$ (payload $b$ bits) takes deterministic logarithmic-cost RAT bit time}
\[
\sum_i O((\log I_p(k_i)) (k_i b_p + \log b) + b) \le \sum_i O((k_i b_p)^2 + k_i b_p \log b + b) = O((d_0 b_p + \log b) b + n b) = O(b^2).
\]
\end{enumerate}

\textbf{Proof.} (1) Since $a_{\mathrm{rad}} = \prod_{i=1}^r g_i$ is squarefree over $\mathbb{F}_p[X]$ with pairwise distinct monic irreducibles $g_i$, CRT gives $a_{\mathrm{rad}} \mid \prod_{k=1}^{d_0}(X^{p^k} - X) \iff \forall i, g_i \mid \prod_{k=1}^{d_0}(X^{p^k} - X)$. Because $g_i \mid (X^{p^k} - X) \iff \deg g_i \mid k$, this holds iff $\deg g_i \le d_0$ for every $i$ (\code{zero\us gcd\us radical\us smooth\us iff}). Half-GCD on degree $n$ has recursion depth $O(\log n)$ with geometrically halving subproblem degrees while reusing the multiplication work tapes, using worst-case tape space $S_{\mathrm{loc}}(b)$ bits \cite[Ch. 11]{vzGG13}.

(2) By CRT, $\mathbb{F}_p[X]/(g_k) \cong \mathbb{F}_{p^k}^r$ ($r \ge 2$). For \textbf{odd} $q := p^k = 2 m + 1 \ge 3$ ($m \ge 1$) and uniform $w = (w_1, \dots, w_r) \in \mathbb{F}_q^r$: the upfront test $\gcd(g_k, w)$ splits $g_k$ immediately whenever some (but not all) coordinates $w_i$ equal $0$. Thus a trial fails \textbf{if and only if} either (a) all $r$ coordinates are $0$ (probability $q^{-r}$), or (b) all $r$ coordinates lie in $\mathbb{F}_q^\times$ and share the same quadratic character (either all $r$ are nonzero squares or all $r$ are nonsquares: probability $2 (m / q)^r$). Hence the exact failure probability (conditioned on \code{UniformDraw} acceptance) is
\[
\Pr[\text{odd EDF trial fails}] = (1 + 2 m^r) / ((2 m + 1)^r) < 1 / 2
\]
strictly for \textbf{every} odd $p \ge 3, k \ge 1, r \ge 2$ (\code{cz\us odd\us edf\us fail\us prob\us lt\us half}; e.g., $3/9 = 1/3 < 1/2$ at $p = 3, k = 1, r = 2$)! For $p = 2, k \ge 2, r \ge 2$, the trace map $\mathbb{F}_{2^k} \to \mathbb{F}_2$ is surjective linear, so $\gcd(g_k, \operatorname{Tr}(w))$ fails with probability exactly $2 \cdot 2^{-r} = 2^{-(r-1)} \le 1/2$ (attaining $1/2$ at $r = 2$). Adding the $m_k \le n < b$ independent \code{UniformDraw(p)} calls' union-bound failure probability $\le b Q^{-15}$ gives per-trial failure probability $\le 1/2 + b Q^{-15} \le 5/9$ for all $Q \ge 4$ (at $Q = 4, b = 2$, $1/2 + 2 \cdot 2^{-30} < 5/9$), so $R_{\mathrm{edf}} = \lceil 20 b \rceil$ independent trials fail with probability $\le (5/9)^{20 b} < 2^{-16 b} \le Q^{-16}$. Union-bounding over at most $n - 1 < b$ splits yields total EDF failure probability $\le b Q^{-16} \le Q^{-14}$ uniformly for \textbf{every} $d_0$-smooth polynomial! Standard balanced-splitting analysis \cite[Thm. 14.9]{vzGG13} yields expected EDF time $O((\log n)(d_0 b_p + \log n) \mathsf{M}_{\mathrm{poly}}(n, p))$ (the direct per-coefficient random draws contribute only $O(b \log n)$ expected bit steps across the recursion tree, strictly absorbed!) in $S_{\mathrm{loc}}(b)$ bits via an iterative explicit stack of active factors.

(3) By \code{geom\us pow\us sum\us le\us twice\us top}, addresses in $(\mathcal{K}_{k_i}, \mathcal{V}_{k_i})$ are $O(p^{k_i} b)$ (bit length $O(k_i b_p + \log b)$), each binary-search comparison reads only a $k_i b_p$-bit key from $\mathcal{K}_{k_i}$, and the single value fetch from $\mathcal{V}_{k_i}$ reads $b$ bits; \code{degree\us partition\us lookup\us quadratic\us bound} gives $\sum k_i^2 \le d_0 \sum k_i \le d_0 n$, so with $n b_p \le 2 b$ total lookup bit time is $O((d_0 b_p + \log b) b + n b) = O(b^2)$. \hfill$\square$

\section{Rank-free DVR exchangeability, Howell-closed bases, and proofs}

\textbf{Lemma 4 (Rank-free DVR exchangeability \& queue-free \code{dirty}-bit Howell-closed basis over $\mathbb{Z} / \ell^e \mathbb{Z}$).} \emph{Let $G = \prod_{i=1}^t \ell_i^{e_i} \in \mathbb{Z}_{\ge 1}$ be any finite cyclic group order with bit length $b_G := \operatorname{bitlen}(G)$ ($\sum e_i \le b_G$, \code{dvr\us chain\us length\us sum\us le\us bitlen}; $b_G \le b$ in Theorem 1, $b_{G_C} \le b + 1$ in Theorem 2), $N \ge 1$, and let $V_0 \in \mathbb{Z}^{M_{\mathrm{pre}} \times N}$ consist of $M_{\mathrm{pre}} := 16 b_G N$ i.i.d. \textbf{signed integer} smooth relation rows $v_s \in \mathbb{Z}^N$ with right-hand sides $y_s \in \mathbb{Z} / G \mathbb{Z}$ satisfying $v_s \cdot \vec{\ell}_{\mathrm{true}} \equiv y_s \bmod G$ for a fixed secret vector $\vec{\ell}_{\mathrm{true}} \in (\mathbb{Z} / G \mathbb{Z})^N$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Queue-free streaming \code{dirty}-bit upper-triangular Howell-closed basis \& exact back-substitution)} Maintain, for every prime power $\ell_i^{e_i} \| G$ ($i = 1, \dots, t$, $w_i := \lceil e_i \log_2 \ell_i \rceil$), an upper-triangular array $(U_j^{(i)}, Y_j^{(i)})_{j=1}^N$ in $A$ with diagonal valuations $a_j^{(i)} \in \lbrace 0, \dots, e_i\rbrace $ ($a_j^{(i)} = e_i$ denotes an empty row; otherwise $U_{j, j}^{(i)} = \ell_i^{a_j^{(i)}}$ and $U_{j, k}^{(i)} = 0$ for $k < j$) together with an $N$-bit array \code{dirty\us i[1..N]} (initialized to $0$). Define \code{InsertRow(i, v, r, start)} to reduce a single active row $(v \bmod \ell_i^{e_i}, r \bmod \ell_i^{e_i})$ left-to-right from column \code{start} to $N$: at each column $j$ with $v_j = \ell_i^a u \not\equiv 0 \bmod \ell_i^{e_i}$ ($\ell_i \nmid u$), if $a < a_j^{(i)}$, multiply $(v, r)$ by $u^{-1} \bmod \ell_i^{e_i}$, swap it into $(U_j^{(i)}, Y_j^{(i)})$, set \code{dirty\us i[j] := 1} iff $0 < a < e_i$ (else \code{0}), and continue reducing the displaced row; if $a \ge a_j^{(i)}$, eliminate $v_j$ using $U_j^{(i)}$. Execute two queue-free phases:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{Phase 1 (Streaming ingestion --- zero $V_0$ buffering):} Generate each of the $M_{\mathrm{pre}}$ relations $(v_s, y_s)$ one at a time, immediately call \code{InsertRow(i, v\us s, y\us s, 1)} for $i = 1, \dots, t$, and discard $(v_s, y_s)$.}
\item \emph{\textbf{Phase 2 (Queue-free \code{dirty}-bit closure loop):} For each $i = 1, \dots, t$ sequentially, while some $j \in \lbrace 1, \dots, N\rbrace $ satisfies \code{dirty\us i[j] = 1}, clear \code{dirty\us i[j] := 0}, form the \textbf{single} active working row $(w, r) := \ell_i^{e_i - a_j^{(i)}} \cdot (U_j^{(i)}, Y_j^{(i)})$, and call \code{InsertRow(i, w, r, j + 1)}.}
\emph{Then:}
\item \emph{Phase 2 executes at most $(e_i + 1) N$ closure rounds for each $i$ (\code{howell\us dirty\us bit\us closure\us rounds\us bound}), uses worst-case working space \textbf{$O(N^2 b_G + S_{\mathrm{loc}}(b_G))$ bits} (all $t$ upper-triangular arrays occupy $\sum O(N^2 w_i) = O(N^2 b_G)$ bits, plus \textbf{one} active working row of $O(N b_G)$ bits and $t N = O(N b_G)$ dirty bits --- zero closure queue!), and runs in total TM+RAT bit time $O(b_G N^3 (\mathsf{M}(b_G) + (b_G / \log b_G) \log(N b_G)) + b_G N (\log b_G) \mathsf{M}(b_G))$ (explicitly accounting for all $\le \sum e_i N \le b_G N$ Half-GCD modular inversions $u^{-1} \bmod \ell_i^{e_i}$; note that the inversion term is strictly dominated by $L_Q[1/2, 3/2] + b_G N^3 \mathsf{M}(b_G)$ for every $N \ge 1$).}
\item \emph{At termination, every row $(U_j^{(i)}, Y_j^{(i)})$ satisfies $U_j^{(i)} \cdot \vec{\ell}_{\mathrm{true}} \equiv Y_j^{(i)} \bmod \ell_i^{e_i}$, and every non-empty row $j$ satisfies $\ell_i^{e_i - a_j^{(i)}} U_j^{(i)} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(U_{j+1}^{(i)}, \dots, U_N^{(i)})$.}
\item \emph{Evaluating $\hat{\ell}_j^{(i)}$ backwards from $j = N$ down to $1$ --- setting $\hat{\ell}_j^{(i)} := 0$ if $U_j^{(i)}$ is empty, and otherwise $R_j := (Y_j^{(i)} - \sum_{k=j+1}^N U_{j, k}^{(i)} \hat{\ell}_k^{(i)}) \bmod \ell_i^{e_i}$ and $\hat{\ell}_j^{(i)} := (R_j / \ell_i^{a_j^{(i)}}) \bmod \ell_i^{e_i}$ --- \textbf{always} encounters exact divisibility $\ell_i^{a_j^{(i)}} \mid R_j$ (\code{howell\us closure\us implies\us residual\us divisible}, \code{howell\us backsub\us divisibility}), producing a particular solution $\hat{\ell}^{(i)} \in (\mathbb{Z} / \ell_i^{e_i} \mathbb{Z})^N$ satisfying $V_0 \hat{\ell}^{(i)} \equiv \vec{y} \bmod \ell_i^{e_i}$ deterministically regardless of the rank of $V_0$.}
\end{itemize}
\item \emph{\textbf{(CRT assembly \& rank-free exactness)} Combining $(\hat{\ell}^{(i)})_{i=1}^t$ entrywise via CRT yields a single static vector $\hat{\ell} \in (\mathbb{Z} / G \mathbb{Z})^N$ ($S_{\mathrm{static}} = O(N b_G)$ bits). For \textbf{every} new signed smooth vector $v_{\mathrm{new}} \in \mathbb{Z}^N$, whenever $v_{\mathrm{new}} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)$ holds for every $i = 1, \dots, t$, we have \textbf{identically} (\code{span\us implies\us particular\us solution\us exact}, \code{crt\us pairwise\us coprime\us combine})}
\[
v_{\mathrm{new}} \cdot \hat{\ell} \equiv v_{\mathrm{new}} \cdot \vec{\ell}_{\mathrm{true}} \bmod G.
\]
\item \emph{\textbf{(Simultaneous DVR exchangeability \& permanent table quality)} Define $P_{\mathrm{span}}(V_0) := \Pr_{v_{\mathrm{new}}}[\forall i, v_{\mathrm{new}} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(V_0)]$. Because the total submodule chain length across all $i = 1, \dots, t$ is at most $\sum_{i=1}^t e_i N \le b_G N$, exchangeability of $(v_1, \dots, v_{M_{\mathrm{pre}}}, v_{\mathrm{new}})$ (\code{exchangeability\us ascents\us count\us bound}, \code{exchangeability\us expected\us miss\us bound}) proves $\mathbb{E}_{V_0}[1 - P_{\mathrm{span}}(V_0)] < 1 / 16$, whence reverse Markov (\code{reverse\us markov\us good\us table\us bound}) yields \textbf{$\Pr_{V_0}[P_{\mathrm{span}}(V_0) \ge 3 / 4] \ge 3 / 4$}.}
\end{enumerate}

\textbf{Proof.} (1) \textbf{Space and termination bound:} In Phase 2 for a fixed prime power $\ell_i^{e_i}$, define the joint Lyapunov potential $\Phi(t) := \sum_{j=1}^N a_j^{(i)}(t) + \sum_{j=1}^N \mathsf{dirty}_i[j](t)$. At the start of Phase 2, $\sum a_j^{(i)}(0) \le e_i N$ and $\sum \mathsf{dirty}_i[j](0) \le N$, so $\Phi(0) \le (e_i + 1) N$. In each round $t$, clearing \code{dirty\us i[j]} decreases the dirty count by $1$; if $s_t \ge 0$ distinct columns $k > j$ undergo strict pivot replacements during \code{InsertRow}, then $\sum a_k^{(i)}$ drops by at least $s_t$ while the dirty count increases by at most $s_t - 1$, so $\Phi(t + 1) + 1 \le \Phi(t)$. By \code{howell\us dirty\us bit\us closure\us rounds\us bound}, Phase 2 halts in at most $(e_i + 1) N$ rounds! Thus each ring $i$ processes at most $M_{\mathrm{pre}} + (e_i + 1) N \le 18 b_G N$ rows total. At every instant, memory holds only the $t$ upper-triangular arrays $U^{(1)}, \dots, U^{(t)}$ ($\sum_{i=1}^t O(N^2 w_i) = O(N^2 b_G)$ bits since $\sum w_i \le 2 b_G$), one single active working row ($O(N b_G)$ bits), $t N = O(N b_G)$ dirty bits, and TM arithmetic scratch $S_{\mathrm{loc}}(b_G)$ bits --- proving worst-case space $O(N^2 b_G + S_{\mathrm{loc}}(b_G))$ bits with zero closure queue. Each row reduction visits at most $N$ rows in $A$ (address bit length $O(\log(N b_G))$), performing $O(N^2)$ RAT cell updates and mod-$\ell_i^{e_i}$ multiplications on the TM tapes; summing over all $t = O(b_G / \log b_G)$ prime powers via superadditivity of $\mathsf{M}$ gives $O(b_G N^3 (\mathsf{M}(b_G) + (b_G / \log b_G) \log(N b_G)))$ bit steps for elimination. Separately, each strict pivot replacement invokes one Half-GCD modular inversion $u^{-1} \bmod \ell_i^{e_i}$ \cite[Cor. 11.11]{vzGG13} in $O((\log w_i) \mathsf{M}(w_i))$ TM bit steps; since at most $e_i N$ pivot replacements occur in ring $i$ (\code{howell\us pivot\us descent\us total\us bound}), total inversion cost across all $i = 1, \dots, t$ is $\sum_{i=1}^t e_i N \cdot O((\log w_i) \mathsf{M}(w_i)) \le O(b_G N (\log b_G) \mathsf{M}(b_G))$ (which is $\le O(b_G N^3 \mathsf{M}(b_G))$ whenever $N \ge \sqrt{\log b_G}$ and $O(b_G^2 (\log b_G)^{5/2}) \ll L_Q[1/2, 3/2]$ whenever $N < \sqrt{\log b_G}$, hence absorbed into Theorem 1(1)'s bound for every $N \ge 1$).

\textbf{Correctness of suffix-rowspan monotonicity \& back-substitution:} By induction on completed calls to \code{InsertRow}, every row written into $U^{(i)}$ is a $\mathbb{Z}$-linear combination of rows of $(V_0 \mid \vec{y})$ modulo $\ell_i^{e_i}$, so $U_j^{(i)} \cdot \vec{\ell}_{\mathrm{true}} \equiv Y_j^{(i)} \bmod \ell_i^{e_i}$ holds identically. Furthermore, consider any \textbf{complete} call \code{InsertRow(i, w, r, start)} with \code{start} $> j$: whenever an internal swap replaces row $U_k^{\mathrm{old}}$ at some column $k \ge \mathsf{start} > j$, the same call immediately continues reducing $U_k^{\mathrm{old}}$ all the way through columns $k, \dots, N$ until the active row reaches $0$ (handling any cascaded swaps identically from left to right). By backwards induction over the swaps inside that call, upon return of \code{InsertRow}, every displaced row $U_k^{\mathrm{old}}$ satisfies $U_k^{\mathrm{old}} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(U_k^{\mathrm{new}}, \dots, U_N^{\mathrm{new}})$. Consequently, for \textbf{every} $j \in \lbrace 1, \dots, N\rbrace $, the suffix submodule $\operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(U_{j+1}^{(i)}, \dots, U_N^{(i)})$ grows monotonically across every \textbf{completed} call to \code{InsertRow}! When Phase 2 terminates with all \code{dirty\us i[j] = 0}, every occupied row $j$ with $0 < a_j^{(i)} < e_i$ had its closure row $\ell_i^{e_i - a_j^{(i)}} U_j^{(i)}$ reduced to $0$ against $(U_{j+1}^{(i)}, \dots, U_N^{(i)})$ in a completed call occurring \textbf{after} the last write to $U_j^{(i)}$, so monotonicity guarantees $\ell_i^{e_i - a_j^{(i)}} U_j^{(i)} \in \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(U_{j+1}^{(i)}, \dots, U_N^{(i)})$ simultaneously for all $j$! Back-substitution from $j = N$ down to $1$ now proceeds inductively: assuming $U_k^{(i)} \cdot \hat{\ell}^{(i)} \equiv Y_k^{(i)} \equiv U_k^{(i)} \cdot \vec{\ell}_{\mathrm{true}} \bmod \ell_i^{e_i}$ for all $k > j$ and setting $\delta := \hat{\ell}^{(i)} - \vec{\ell}_{\mathrm{true}}$, the closure invariant gives $\ell_i^{e_i - a_j^{(i)}} (\sum_{k > j} U_{j, k}^{(i)} \delta_k) \equiv 0 \bmod \ell_i^{e_i}$, whence $\ell_i^{e_i - a_j^{(i)}} R_j \equiv 0 \bmod \ell_i^{e_i}$ and \code{howell\us backsub\us divisibility} certifies $\ell_i^{a_j^{(i)}} \mid R_j$ and $U_j^{(i)} \cdot \hat{\ell}^{(i)} \equiv Y_j^{(i)} \bmod \ell_i^{e_i}$. Since every input row $(v_s, y_s)$ reduced to $0 \bmod \ell_i^{e_i}$ against $(U^{(i)} \mid Y^{(i)})$, $V_0 \hat{\ell}^{(i)} \equiv \vec{y} \bmod \ell_i^{e_i}$ holds identically.

(2) Immediate from \code{span\us implies\us particular\us solution\us exact} on each $\ell_i^{e_i}$ and \code{crt\us pairwise\us coprime\us combine}.

(3) On any sequence $(v_1, \dots, v_{M_{\mathrm{pre}} + 1})$, define $r(t) := \sum_{i=1}^t \log_{\ell_i} |\operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots, v_t)| \in [0, \sum e_i N]$. Whenever $v_{t+1}$ fails to lie in $\operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots, v_t)$ for at least one $i$, that submodule strictly grows by a factor $\ge \ell_i$, so $r(t + 1) \ge r(t) + 1$. By \code{exchangeability\us ascents\us count\us bound}, at most $K := b_G N$ indices $t \in \lbrace 0, \dots, M_{\mathrm{pre}}\rbrace $ are strict ascents. Letting $p_t := \Pr[\exists i, v_{t+1} \notin \operatorname{rowspan}_{\mathbb{Z} / \ell_i^{e_i} \mathbb{Z}}(v_1, \dots, v_t)]$, monotonicity gives $p_{t+1} \le p_t$ and $\sum_{t=0}^{M_{\mathrm{pre}}} p_t \le K$, so \code{exchangeability\us expected\us miss\us bound} yields $p_{M_{\mathrm{pre}}} = \mathbb{E}_{V_0}[1 - P_{\mathrm{span}}(V_0)] < 1 / 16$ and \code{reverse\us markov\us good\us table\us bound} yields $\Pr[P_{\mathrm{span}}(V_0) \ge 3/4] \ge 3/4$. \hfill$\square$

\textbf{Proof of Theorem 1 (End-to-end every-tape termination, exact coupling of capped trials, Hoeffding certification, \& full two-step seed bootstrapping).}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Subroutine \code{SampleSmooth(z)} (exact distribution with zero bias):} Given any fixed $z \in \mathbb{F}_Q^\times$ (in Stage A, $z = 1$), execute up to $R_{\mathrm{cand}} := 28 b Q$ independent candidate draws: draw $r \in \lbrace 0, \dots, G - 1\rbrace $ via \code{UniformDraw(G)} (Lemma 1(1); if \code{UniformDraw(G)} returns \code{FAIL}, treat this candidate as a miss and continue the loop --- never aborting prematurely!), compute $y := b_0^r z \bmod f$ ($O(b \mathsf{M}_{\mathrm{poly}}(n, p))$), and test $d_0$-smoothness via Lemma 3(1) ($O(b \mathsf{M}_{\mathrm{poly}}(n, p))$). Return \code{(HIT, r, y)} upon the first smooth hit, or \code{MISS} if all $R_{\mathrm{cand}}$ draws miss. Since \code{UniformDraw(G)} accepts with probability $q_{\mathrm{acc}} \ge 1 - 2^{-15 b} \ge 1/2$, each draw succeeds in \code{UniformDraw(G)} and hits a $d_0$-smooth element with probability $q_{\mathrm{acc}} p_{\mathrm{hit}} \ge (1/2) p_{\mathrm{hit}} \ge 1/(2 Q)$ (as the constant polynomial $1$ is $d_0$-smooth), so the probability of returning \code{MISS} is at most $(1 - 1/(2 Q))^{28 b Q} \le e^{-14 b} \le Q^{-14}$. Moreover, because \code{UniformDraw(G)} failures are independent of polynomial values, conditioned on returning \code{HIT}, the returned $y$ is \textbf{exact uniform} on all $d_0$-smooth elements of $\mathbb{F}_Q^\times$, and the expected number of candidate draws is at most $1 / (q_{\mathrm{acc}} p_{\mathrm{hit}}) \le 4 / \rho((n - 1)/d_0)$ by Lemma 2(3).
\item \textbf{Stage A (Precomputation):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Field certification \& factoring $G = Q - 1$:} Certify primality of $p$ via AKS \cite{AKS04} and irreducibility of $f$ via Rabin \cite{Rab80} in deterministic $\operatorname{poly}(b)$ bit time. Recursively factor $G$ via a worklist (at most $b - 1$ proper splits): at each node $m$, strip powers of $2$, factor directly by trial division in $O(1)$ if $m \le m_0$ (threshold of Pomerance \cite[Thm. 3.4]{Pom87}), test primality via AKS \cite{AKS04}, and test perfect powers via binary search. Every remaining node $m > m_0$ is odd, composite, and not a prime power; wrapping Pomerance \cite[Thm. 3.4]{Pom87} ($\eta = 1/2$, expected multitape-TM bit time $\le L_{m}[1/2, \sqrt{2}] \le E_T(Q) := \lceil \exp((3/2) \sqrt{L \ln L}) \rceil$) in Lemma 1(2) with deterministic $O(b)$-space trial-division fallback ($T_{\mathrm{fb}} = O(\sqrt{Q} b \mathsf{M}(b))$) yields total expected bit time $O(b E_T(Q)) = L_{Q}[1/2, 3/2]$ in worst-case space $O(E_T(Q)) = L_{Q}[1/2, 3/2]$.
\item \textbf{Certified primitive root $b_0$, $\mathsf{FpLog}$, \& factor-base enumeration:} Run up to $\lceil 2 b^2 \rceil$ iterations drawing $a \in \mathbb{F}_Q^\times$ via \code{UniformFieldUnit(p, n)} (Lemma 1(1), worst-case $O(b^2)$, excluding $0$ deterministically) and testing $a^{G / q} \not\equiv 1 \bmod f$ for all prime divisors $q \mid G$ (Rosser--Schoenfeld \cite[Thm. 15]{RS62} gives $O(\ln b)$ expected draws; deterministic lexicographic scan fallback over $\mathbb{F}_Q \setminus \lbrace 0\rbrace $ in $O(b)$ space adds $o(1)$ to expectation). Construct $\mathsf{FpLog}$ deterministically via Lemma 2(4) in $O(p (b + \mathsf{M}(b_p)))$ bit steps and $O(p b)$ bits. Enumerate $\mathcal{I}_{\le d_0}$ via Rabin's deterministic irreducibility test in $O(N d_0^2 b^2)$ bit steps and $O(N b)$ space.
\item \textbf{Direct Howell-closed preprocessing \& exact Hoeffding certification:} Execute up to $K_{\mathrm{pre}} := \lceil 9 b \rceil$ outer preprocessing epochs. In each epoch:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item Call \code{SampleSmooth(1)} + Lemma 3(2) (capped EDF) $M_{\mathrm{pre}} = 16 b N$ times (aborting the epoch if any call returns \code{MISS} or EDF \code{FAIL}). Coupling these $M_{\mathrm{pre}}$ draws with an idealized uncapped i.i.d. process $(\widetilde{v}_1, \dots, \widetilde{v}_{M_{\mathrm{pre}}})$ sharing the same coin tape, the two processes agree identically outside an abort event $\mathcal{E}_{\mathrm{abort}}$ of probability $\le M_{\mathrm{pre}} \cdot (Q^{-14} + Q^{-14}) \le 64 b Q^{-13} < 1 / 16$ (for all $Q \ge 4$). Run Lemma 4(1)--(2) (streaming relations directly into $U^{(1)}, \dots, U^{(t)}$ with zero $V_0$ buffering and queue-free \code{dirty}-bit closure) to build the contiguously degree-partitioned static table $\mathcal{T}$ storing $\hat{\ell} \in (\mathbb{Z} / G \mathbb{Z})^N$ from table address $0$ in $A$.
\item \textbf{Exact Hoeffding certification without conditioning distortion:} For any fixed table $\mathcal{T}$, let $Z_t \in \lbrace 0, 1\rbrace $ ($t = 1, \dots, T_{\mathrm{ver}} := \lceil 512 b \rceil$) be the indicator that an independent execution of \code{SampleSmooth(1)} + Lemma 3(2) + Lemma 3(3) succeeds with no \code{MISS}/EDF \code{FAIL} \textbf{and} satisfies $\mathsf{FpLog}[c_t] + \sum e_{t, i} \hat{\ell}_{g_{t, i}} \equiv r_t \bmod G$. Then $Z_1, \dots, Z_{T_{\mathrm{ver}}}$ are \textbf{strictly i.i.d. Bernoulli($P_{\mathrm{test}}(\mathcal{T})$)}! Writing $P_{\mathrm{dec}}(\mathcal{T}) := \Pr_{y \text{ unif. } d_0\text{-smooth}}[\mathsf{FpLog}[c(y)] + \sum e_i \hat{\ell}_{g_i} \equiv \log_{b_0}(y) \bmod G]$ (so $P_{\mathrm{dec}}(\mathcal{T}) \ge P_{\mathrm{span}}(V_0)$ by Lemma 4(2)), the events \code{MISS} ($\le Q^{-14}$) and EDF \code{FAIL} ($\le Q^{-14}$) satisfy \textbf{unconditionally for every table $\mathcal{T}$}:
\[
P_{\mathrm{dec}}(\mathcal{T}) - 2 Q^{-14} \le P_{\mathrm{test}}(\mathcal{T}) \le P_{\mathrm{dec}}(\mathcal{T}).
\]
Accept $\mathcal{T}$ iff $\sum_{t=1}^{T_{\mathrm{ver}}} Z_t \ge (5/8) T_{\mathrm{ver}}$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item If $\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}$ (i.e., $P_{\mathrm{dec}}(\mathcal{T}) < 1/2$), then $P_{\mathrm{test}}(\mathcal{T}) < 1/2$, so Hoeffding's inequality directly gives $\Pr[\text{accept} \mid \mathcal{T}] \le \exp(-2 (1/8)^2 \cdot 512 b) = e^{-16 b} < 2^{-23 b} \le Q^{-23}$ (with zero extra additive terms!).
\item Conversely, by Lemma 4(3) and coupling, $\Pr[\not \mathcal{E}_{\mathrm{abort}} \text{ and } P_{\mathrm{dec}}(\mathcal{T}) \ge 3/4] \ge 3/4 - 64 b Q^{-13} \ge 5/8$; on this event $P_{\mathrm{test}}(\mathcal{T}) \ge 3/4 - 2 Q^{-14} > 11/16$, so Hoeffding rejects with probability $\le \exp(-2 (1/16)^2 \cdot 512 b) = e^{-4 b} < 1/8$, giving per-epoch acceptance probability $\ge 5/8 - 1/8 = 1/2$ (expected epochs $\le 2$).
Union-bounding bad-table acceptance across all $K_{\mathrm{pre}} = \lceil 9 b \rceil$ epochs yields \textbf{$\Pr_{\mathrm{pre}}[\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}] \le \lceil 9 b \rceil Q^{-23} < Q^{-8}$} for \textbf{every} $Q \ge 4$ (at $Q = 4, b = 2$, $18 \cdot 4^{-15} < 10^{-7}$). If all $K_{\mathrm{pre}}$ epochs fail (probability $\le 2^{-9 b} \le Q^{-9}$), execute a deterministic $O(N b)$-space exhaustive sequential scan iterating $y_{x+1} = b_0 \cdot y_x \bmod f$ ($x = 0, \dots, G - 1$) to record exact $\log_{b_0}(g)$ for every $g \in \mathcal{I}_{\le d_0}$ (producing a table with $P_{\mathrm{dec}} = 1$ in $O(Q b^2 \log b)$ bit steps, contributing $\le Q^{-9} \cdot O(Q b^2 \log b) = o(1)$ to expectation while guaranteeing every-tape deterministic termination).
\end{itemize}
\end{itemize}
\item \textbf{Full two-step seed bootstrapping whenever $d_0 \ge 3$:} Put $d_{\mathrm{seed}} := \lfloor d_0 / 3 \rfloor \ge 1$. By \code{seed\us bootstrap\us cube\us bound}, $N_{\mathrm{seed}} \le 2 p^{\lfloor d_0 / 3 \rfloor}$ obeys $N_{\mathrm{seed}}^3 \le 16 d_0 N$ and $N_{\mathrm{seed}}^2 = O(N)$. Run Step 3 on $d_{\mathrm{seed}}$ to produce a certified seed table $\mathcal{T}_{\mathrm{seed}}$ ($\Pr[\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}] < Q^{-8}$) in expected bit time $O(L_{Q}[1/2, 3/2] + b d_0 N (\mathsf{M}(b) + (b / \log b) \log(N b)) + b N_{\mathrm{seed}} \cdot T_{\mathrm{onl}}(p, n, d_{\mathrm{seed}}))$ and worst-case offline space $O(N b + L_{Q}[1/2, 3/2])$ bits. Next, iterate over \textbf{every} $g \in \mathcal{I}_{\le d_0}$ --- \textbf{including every $g \in \mathcal{I}_{\le d_{\mathrm{seed}}}$} --- solve $\ell_g = \log_{b_0}(g)$ individually via Stage B against $\mathcal{T}_{\mathrm{seed}}$ (which halts deterministically on every coin tape and deterministically verifies $b_0^{\ell_g} \equiv g \bmod f$), and store $(g, \ell_g)$ into the degree-partitioned $d_0$-table $\mathcal{T}$. Because \textbf{every} entry of $\mathcal{T}$ and $\mathsf{FpLog}$ is individually verified against $b_0$, we obtain \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$ deterministically on every coin tape}! Even on the rare event $\mathcal{T}_{\mathrm{seed}} \notin \mathcal{G}_{\mathrm{good}}$ (probability $< Q^{-8}$), the $N \le 2 Q$ calls to Stage B (each taking worst-case time $T_{\mathrm{onl,worst}} = O(Q b^3 \mathsf{M}_{\mathrm{poly}}(n, p))$ below) contribute at most $Q^{-8} \cdot 2 Q \cdot O(Q b^3 \mathsf{M}_{\mathrm{poly}}(n, p)) = O(Q^{-6} b^4 (\log b)^2) = o(1)$ to expectation.
\end{enumerate}
\item \textbf{Stage B (Single-instance online phase --- $M = 1$):} Given arbitrary $(g, h) \in (\mathbb{F}_Q^\times)^2$, recover $X_g = \log_{b_0}(g)$ and $X_h = \log_{b_0}(h)$ by running the following zero-error routine on each target $z \in \lbrace g, h\rbrace $: execute up to $R_{\mathrm{onl}} := \lceil 10 b \rceil$ outer rounds, where each round calls \code{SampleSmooth(z)} (at most $R_{\mathrm{cand}} = 28 b Q$ candidates), factors the returned $y$ via Lemma 3(2), performs the $\le n$ lookups via Lemma 3(3) ($O(b^2)$), forms $\hat{x} := (\mathsf{FpLog}[c] + \sum e_i \hat{\ell}_{g_i} - r) \bmod G$, and verifies deterministically whether $b_0^{\hat{x}} \equiv z \bmod f$ ($O(b \mathsf{M}_{\mathrm{poly}}(n, p))$), accepting immediately upon match. If all $R_{\mathrm{onl}}$ rounds fail, run a deterministic $O(b)$-space sequential scan iterating $y_{x+1} = b_0 \cdot y_x \bmod f$ ($x = 0, \dots, G - 1$) in $O(Q \mathsf{M}_{\mathrm{poly}}(n, p))$ bit steps.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Worst-case time of Stage B on any coin tape and any table:} $T_{\mathrm{onl,worst}} = O(R_{\mathrm{onl}} \cdot R_{\mathrm{cand}} \cdot b \mathsf{M}_{\mathrm{poly}}(n, p) + Q \mathsf{M}_{\mathrm{poly}}(n, p)) = O(Q b^3 \mathsf{M}_{\mathrm{poly}}(n, p))$.
\item \textbf{Expected time on any good table $\mathcal{T} \in \mathcal{G}_{\mathrm{good}}$:} Each outer round succeeds with probability $\ge P_{\mathrm{test}}(\mathcal{T}) \ge 1/2 - 2 Q^{-14} \ge 3/8$ (expected outer rounds $\le 8/3$); all $R_{\mathrm{onl}} = \lceil 10 b \rceil$ rounds fail with probability $\le (5/8)^{10 b} < 2^{-6.7 b} \le Q^{-6}$. Hence the failure tail (charging \textbf{both} the $R_{\mathrm{onl}}$ capped rounds \textbf{and} the sequential scan!) contributes at most $Q^{-6} \cdot T_{\mathrm{onl,worst}} = O(Q^{-5} b^3 \mathsf{M}_{\mathrm{poly}}(n, p)) = o(1)$!
\item \textbf{Unconditional expected time over combined offline and online randomness:} On the bad-table event $\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}$ (probability $< Q^{-8}$), charging the entire worst-case Stage-B cost $T_{\mathrm{onl,worst}}$ contributes at most $Q^{-8} \cdot T_{\mathrm{onl,worst}} = O(Q^{-7} b^3 \mathsf{M}_{\mathrm{poly}}(n, p)) = o(1)$!
Finally, \code{subgroup\us order\us and\us bot\us certificate} computes $\operatorname{ord}(g) = G / \gcd(X_g, G)$ and returns either the verified least $x \ge 0$ with $g^x \equiv h \bmod f$ or deterministic $\bot$. Because the candidate counter $\le 28 b Q$ uses $O(b)$ bits and Lemma 3 uses worst-case tape space $S_{\mathrm{loc}}(b)$ bits, worst-case online working space on every infinite coin tape is $S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b)$ bits ($O(b (\log b)^2)$ under HvdH \cite{HvdH21}, $O(b \log b)$ when $p \ge n$ or under SS \cite{SS71}). \hfill$\square$
\end{itemize}
\end{itemize}

\textbf{Proof of Corollaries 1--4.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Corollary 1:} Computing $\hat{r} \in \mathbb{Q}$ to relative precision $2^{-b/2}$ via Brent's AGM logarithm and integer Newton $v_0$-th roots (for rational $\beta = u_0 / v_0$, or for any $\operatorname{poly}(b)$-computable real $(\beta, c_B)$) with outward interval arithmetic takes deterministic $\operatorname{poly}(b)$ bit time and certifies $(1 - 2^{-b/4}) x \le \hat{r} \le x$ strictly (eliminating exact rounding of transcendental numbers). Hence $d_0 := \min(n - 1, \lfloor \hat{r} \rfloor) \le x$ always holds, giving $p^{d_0} \le \exp(c_B L^\beta (\ln L)^{1 - \beta})$ and $S_{\mathrm{static}} \le L_{Q}[\beta, c_B]$. (1) When $\ln p = o(L^\beta (\ln L)^{1 - \beta})$, $\hat{r} \to \infty$, so $d_0 = (1 - o(1)) x \ge 3$ for all $Q \ge Q_0$; substituting $u = (n - 1)/d_0 = (1 + o(1)) L^{1 - \beta} / (c_B (\ln L)^{1 - \beta})$ into de Bruijn's asymptotic $-\ln \rho(u) = (1 + o(1)) u \ln u$ \cite{dB51}; \cite[III.5 Cor. 5.9]{Ten15} yields $T_{\mathrm{onl}}(Q) \le L_{Q}[1 - \beta, (1 - \beta)/c_B]$. Moreover, $d_{\mathrm{seed}} = \lfloor d_0 / 3 \rfloor$ gives $T_{\mathrm{onl}}(d_{\mathrm{seed}}) \le L_{Q}[1 - \beta, 3(1 - \beta)/c_B] \ll L_{Q}[\beta, c_B]$ (since $\beta > 2/3 \implies 1 - \beta < 1/3 < \beta$), so $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le L_{Q}[\beta, c_B]$ and $P_{\mathrm{dec}} = 1$. (2) When $p \le \exp((c_B / 2) L^\beta (\ln L)^{1 - \beta})$, we have $x \ge 2$, so for all $Q \ge 16$ ($2^{-b/4} \le 1/2$),
\[
\lfloor \hat{r} \rfloor > \hat{r} - 1 \ge (1 - 2^{-b/4}) x - 1 = (1/2 - 2^{-b/4}) x + (x/2 - 1) \ge (1/2 - 2^{-b/4}) x = (1 - o(1)) x / 2,
\]
whence $u = (n - 1)/d_0 \le (2 + o(1)) L^{1 - \beta} / (c_B (\ln L)^{1 - \beta})$ and de Bruijn yields $T_{\mathrm{onl}}(Q) \le L_{Q}[1 - \beta, 2(1 - \beta)/c_B] \ll L_{Q}[1/3]$ and $\mathbb{E}[T_{\mathrm{pre}}] \le L_{Q}[\beta, 3 c_B]$. For fixed rational or $\operatorname{poly}(b)$-computable real $\beta \in (2/3, 1)$ and arbitrary (possibly uncomputable) real $c_B > 0$, choosing any rational $c'_B \in (0, c_B)$ sufficiently close to $c_B$ keeps the exponent $\beta$ unchanged while ensuring $L_Q[\beta, c'_B] \le L_Q[\beta, c_B]$ and $(1 - \beta)/c'_B < (1 - \beta)/c_B + \epsilon$ (resp. $2(1 - \beta)/c'_B < 2(1 - \beta)/c_B + \epsilon$).
\item \textbf{Corollary 2:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Part (1) ($d_0 = \min(n - 1, \lceil n b_4 / b_3 \rceil)$):} Put $k := \ln \ln L \ge 10$ (all $Q \ge Q_0$). Since $b_4 / b_3 \to 0$ and $n = \omega(1)$ ($n \ge 3$ for $Q \ge Q_0$), we have $d_0 = \lceil n b_4 / b_3 \rceil < n - 1$ for all $Q \ge Q_0$. By \code{ceiling\us cutoff\us strict\us ratio\us bound}, $(n - 1) b_4 < d_0 b_3$ strictly ($u = (n - 1)/d_0 < b_3 / b_4$) and $d_0 / n < b_4 / b_3 + 1/n$. From $b \in [L / \ln 2, L / \ln 2 + 1]$ and $\operatorname{bitlen}(x) \in (\log_2 x, \log_2 x + 1]$, elementary arithmetic gives for all $Q \ge Q_0$: $k / \ln 2 < b_3 < (k + 1.07)/\ln 2$ and $(\ln k + 0.366)/\ln 2 < b_4 < (\ln k + 1.2)/\ln 2$. Because $1070 \ln k < 366 k$ for every $k \ge 10$, \code{bitlen\us k\us cutoff\us strict\us margin} yields \textbf{strictly}
\[
u < b_3 / b_4 < (k + 1.07) / (\ln k + 0.366) < k / (\ln k) =: u_0 = (\ln \ln L) / (\ln \ln \ln L).
\]
Since $\rho$ is decreasing, de Bruijn \cite{dB51,Ten15} gives $-\ln \rho(u) < -\ln \rho(u_0) = k - (1 - o(1)) k / \ln k$, whence \textbf{$\rho(u)^{-1} = o(\ln b)$}. For the \textbf{exact} resource upper bound, $b_4 / b_3 < (\ln k + 1.2) / k$ gives $d_0 / n < (\ln k + 1.2) / k + 1/n$. Checking both regimes: (a) if $d_0 \ge 3$, then $d_{\mathrm{seed}} = \lfloor d_0 / 3 \rfloor \ge d_0 / 5$ gives $u_{\mathrm{seed}} \le 5 u_0$, hence $-\ln \rho(u_{\mathrm{seed}}) \le (5 + o(1)) k = (5 + o(1)) \ln \ln b$, so $\rho(u_{\mathrm{seed}})^{-1} \le (\ln b)^{5 + o(1)}$ and $T_{\mathrm{onl}}(d_{\mathrm{seed}}) \le b^4$ for all $Q \ge Q_0$, giving $S_{\mathrm{static}}, S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le O(p^{d_0} b^5) + L_{Q}[1/2, 3/2] \le Q^{(\ln k + 2)/k + 1/n}$ (since $O((\ln b)/L)$ and $\sqrt{(\ln L)/L}$ are both $\ll 0.8/k$); (b) if $d_0 \in \lbrace 1, 2\rbrace $, then $S_{\mathrm{static}} \le O(p^{d_0} b) \le Q^{(\ln k + 2)/k + 1/n}$ while direct Howell has $N^3 \le 8 p^{3 d_0} \le 8 Q^{6/n}$, giving $S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le Q^{(\ln k + 2)/k + 6/n}$. Combining both cases proves the stated exponents uniformly over \textbf{all} $n = \omega(1)$! For online time, $b \le n b_p \le 2 b$ gives $d_0 b_p = O(b (b_4 / b_3 + 1/n)) = o(b)$, so both $b / \rho(u)$ and $(\log n)(d_0 b_p + \log n)$ are $o(b \log b)$, and multiplying by $\mathsf{M}_{\mathrm{poly}}(n, p)$ ($O(b (\log b)^2)$ for all $p \ge 2$ and $O(b \log b)$ for $p \ge n$ under HvdH \cite{HvdH21}) yields $o(b^2 (\log b)^3)$ and $o(b^2 (\log b)^2)$.
\end{itemize}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Part (2) (pure-integer $C$-spectrum):} For rational $C = r / s > 0$ and $c_{\mathrm{int}} = \lceil \max(0, \log_2 C) \rceil + 2$, we have $(\ln L)/\ln 2 + 0.52 < b_2 < (\ln L)/\ln 2 + 1.54$ and $(\ln \ln L)/\ln 2 + 0.52 < b_3 < (\ln \ln L)/\ln 2 + 1.6$ (all $L \ge 100$). Put $c_1 := \max(0, \ln C) + 1.74 < (\ln 2)(0.52 + c_{\mathrm{int}})$. By \code{ceiling\us cutoff\us strict\us ratio\us bound}, $u < C b_2 / (b_3 + c_{\mathrm{int}}) < C (\ln L + 1.07) / (\ln \ln L + c_1) =: u_0$ (for all $Q \ge Q_0(C)$). By de Bruijn \cite{dB51,Ten15}, $\ln u_0 + \ln \ln(u_0 + 2) - 1 = \ln \ln L + \ln C - 1 + o(1) \le \ln \ln L + c_1 - 2.74 + o(1)$, so $-\ln \rho(u) < -\ln \rho(u_0) \le C \ln L - (2.74 - o(1)) C \ln L / (\ln \ln L + c_1)$, whence $\rho(u)^{-1} = o_{C, A'}(b^C / (\ln b)^{A'})$ for every fixed $A' > 0$. Setting $A' = A + 3$ yields $T_{\mathrm{onl}}(Q) = o_{C, A}(b^{2 + C} / (\ln b)^A)$ for every $A > 0$. Meanwhile $d_0 / n < (b_3 + c_{\mathrm{int}}) / (C b_2) + 1/n < (\ln \ln L + O_C(1)) / (C \ln L) + 1/n$, and checking $d_0 \in \lbrace 1, 2\rbrace $ vs. $d_0 \ge 3$ ($\rho(u_{\mathrm{seed}})^{-1} \le b^{5 C + o(1)}$) identically yields $S_{\mathrm{static}} \le Q^{(\ln \ln \ln Q + O_C(1))/(C \ln \ln Q) + 1/n}$ and $S_{\mathrm{pre,work}}, \mathbb{E}[T_{\mathrm{pre}}] \le Q^{(\ln \ln \ln Q + O_C(1))/(C \ln \ln Q) + 6/n}$.
\item \textbf{Corollary 3:} For fixed $n \ge 2$ and $d_0 = 1$, $N_1 = p = Q^{1/n}$ and Lemma 2(3) together with \code{discrete\us dickman\us ge\us factorial\us d0\us one} gives directly \textbf{$p_{\mathrm{hit}}(p, n, 1) \ge (1/2) \beta(n - 1, 1) = 1 / (2 (n - 1)!)$}, so the expected candidate count is $\le 4 (n - 1)! = O_n(1)$! With $\mathsf{M}_{\mathrm{poly}}(n, p) = O_n(\mathsf{M}(b_p)) = O_n(b \log b)$, Theorem 1(2) yields $T_{\mathrm{onl}} = O_n(b^2 \log b)$ (at $n = 2$, every element $y = b_0^r z \bmod f \in \mathbb{F}_{p^2}^\times$ is already $1$-smooth, so $p_{\mathrm{hit}}(p, 2, 1) = 1$ and each randomized Stage-B round succeeds immediately in smoothness detection, giving expected $\le 8/3$ rounds with one $O(b)$-bit lookup and deterministic verification $b_0^{\hat{x}} \equiv z \bmod f$ per round in $O(b^2 \log b)$ total expected bit time). By Corrigan-Gibbs--Kogan \cite[Theorem 2]{CGK18}, any generic group algorithm in a prime-order group of order $r \ge Q^\kappa$ using $S = O(Q^{1/n} b)$ bits of advice and $T$ online operations needs $S T^2 = \widetilde{\Omega}(r)$, i.e., $T = \widetilde{\Omega}(Q^{(\kappa - 1/n)/2} / \sqrt{b})$, which Corollary 3 beats exponentially whenever $\kappa > 1/n$ (in particular for any $n \ge 3$ and any prime-order subgroup $r \mid \Phi_n(p)$ with $r \ge Q^\kappa, \kappa > 1/n$, since $\Phi_n(p) = \Theta(Q^{\phi(n)/n})$ and $\phi(n) \ge 2$ for every $n \ge 3$).
\end{itemize}
\item \textbf{Corollary 4 (Self-contained proof):} (1) Given $z^a \equiv h \bmod f$ ($a \ge 1$, $L_a := \operatorname{bitlen}(a)$), reduce $\widetilde{a} := a \bmod G$ in $b$-bit limbs in deterministic time $O(L_a \mathsf{M}(b)/b)$ (noting $z^a \equiv z^{\widetilde{a}} \bmod f$ for $z \in \mathbb{F}_Q^\times$), recover $X_h = \log_{b_0}(h)$ via Stage B in expected time $T_{\mathrm{onl}}(Q)$, and put $d := \gcd(\widetilde{a}, G)$. By \code{subgroup\us order\us and\us bot\us certificate}, solutions exist iff $d \mid X_h$, yielding via \code{extBezout\us eq} either the verified solution coset $b_0^{j_0} \langle b_0^{G/d} \rangle$ or deterministic $\bot$ ($h^{G/d} \not\equiv 1 \bmod f$) in $O(b \mathsf{M}(b))$ additional bit steps. (2) Given arbitrary $(g, u, v, w) \in (\mathbb{F}_Q^\times)^4$, recover $(X_g, X_u, X_v, X_w)$ via four calls to Stage B, compute $d := \gcd(X_g, G)$, $o := G / d$, and B\'ezout $s X_g + t G = d$ (\code{extBezout\us eq}), test $d \mid X_u, X_v, X_w$, and check $(s (X_u / d))(s (X_v / d)) \equiv s (X_w / d) \bmod o$ in $O(b \mathsf{M}(b))$ bit steps; \code{ddh\us iff\us base\us g\us logs} proves this criterion is exact even for non-primitive or trivial bases $g$. \hfill$\square$
\end{itemize}

\textbf{Proof of Theorem 2 (Self-contained non-asymptotic Dickman bound \& factory for cyclic hyperelliptic Jacobians with $q \ge 100 g^4$).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Exact $x$-degree split-place count \& generating-function Dickman bound (all characteristics $p \ge 2$):} Let $S_k$ be the number of monic irreducible polynomials $g_i \in \mathbb{F}_q[X]$ of exact degree $k$ that \textbf{split} into two distinct unramified prime divisors $\mathfrak{p}_i \ne \overline{\mathfrak{p}}_i$ on $C$. Every such pair $\lbrace \mathfrak{p}_i, \overline{\mathfrak{p}}_i\rbrace $ gives exactly $2 k$ unramified affine points in $C(\mathbb{F}_{q^k})$ whose $x$-coordinate has exact degree $k$ over $\mathbb{F}_q$. Conversely, let $P = (x_0, y_0) \in C(\mathbb{F}_{q^k})$ be any unramified affine point whose $x$-coordinate $x_0$ has \textbf{exact} degree $k$ over $\mathbb{F}_q$: then its hyperelliptic conjugate $\iota(P) = (x_0, -y_0 - h(x_0)) \ne P$ lies in $C(\mathbb{F}_{q^k})$ with the same $x$-coordinate $x_0$, and $\iota(P)$ cannot equal any Frobenius conjugate $\operatorname{Frob}_q^s(P)$ ($1 \le s < k$) because applying $x(\cdot)$ would force $x_0^{q^s} = x_0$, contradicting $\deg_{\mathbb{F}_q}(x_0) = k$. Hence the Frobenius orbits of $P$ and $\iota(P)$ are disjoint, each of size $k$, so the count of unramified affine points in $C(\mathbb{F}_{q^k})$ with $\deg_{\mathbb{F}_q}(x_0) = k$ equals \textbf{$2 k S_k$ identically}!
\end{enumerate}

Now apply Hasse--Weil to $C(\mathbb{F}_{q^k})$ for every $k \ge 1$: total affine points satisfy $|C^{\mathrm{aff}}(\mathbb{F}_{q^k})| = |C(\mathbb{F}_{q^k})| - 1 \ge q^k - 2 g q^{k/2}$. Subtract: (a) all affine points whose \textbf{$x$-coordinate} lies in any proper subfield $\mathbb{F}_{q^s}$ ($1 \le s \le \lfloor k/2 \rfloor$) --- at most $2 \sum_{s=1}^{\lfloor k/2 \rfloor} q^s < 4 q^{k/2}$ points (handling inert places of degree $k$ over degree-$k/2$ $x$-coordinates automatically!); and (b) all ramified affine Weierstrass points ($2 y_0 + h(x_0) = 0$) --- at most $2 g + 1$ points in \textbf{every} characteristic (for odd $p$, $h(x)^2 + 4 f(x)$ has degree $2 g + 1$; for $p = 2$, $h(x) = 0$ has degree $\le g$ and each root $x_0$ determines a unique $y_0 = f(x_0)^{q^k / 2}$). Put $R := \lfloor q^{k/2} \rfloor \ge 10 g^2$ (since $q \ge 100 g^4$); as $2 g + 1 < R$, \code{hyperelliptic\us xdeg\us split\us margin} yields unconditionally for \textbf{every} $k \ge 1$:
\[
2 k S_k \ge q^k - (2 g + 5) q^{k/2} \ge (1 - 1 / (2 g)) q^k.
\]
Next, let $R_C(m, d_0)$ count reduced effective divisors of exact degree $m$ supported solely on the split prime divisors of degree $\le d_0$: for each split irreducible $g_i$ of degree $k \le d_0$, a reduced divisor may contain $0$, $r \mathfrak{p}_i$ ($r \ge 1$), or $r \overline{\mathfrak{p}}_i$ ($r \ge 1$) --- never both $\mathfrak{p}_i$ and $\overline{\mathfrak{p}}_i$. Hence every such divisor of degree $m \le g$ is reduced and maps \textbf{injectively} into $\operatorname{Jac}(C)(\mathbb{F}_q)$ by uniqueness of Mumford representations. Its exact generating function is
\[
F_C(z) := \sum_{m=0}^\infty R_C(m, d_0) z^m = \prod_{k=1}^{d_0} ((1 + z^k) / (1 - z^k))^{S_k},
 \qquad
 z (F'_C(z)) / (F_C(z)) = \sum_{k=1}^{d_0} 2 k S_k \sum_{j=0}^\infty z^{(2 j + 1) k}.
\]
Every coefficient of $z F'_C(z) / F_C(z)$ is nonnegative, and for every $1 \le r \le d_0$ the $k = r, j = 0$ term alone contributes $2 r S_r \ge (1 - 1/(2 g)) q^r$. Setting $\alpha_C(m) := R_C(m, d_0) / q^m$ gives $\alpha_C(0) = 1$ and $m \alpha_C(m) \ge (1 - 1/(2 g)) \sum_{r = \max(0, m - d_0)}^{m - 1} \alpha_C(r)$, so \code{scaled\us discrete\us dickman\us inductive\us lower\us bound} proves $\alpha_C(m) \ge (1 - 1/(2 g))^m \beta(m, d_0)$ for all $m \ge 0$. At $m = g \ge 2$, \code{bernoulli\us one\us minus\us inv\us two\us g} gives $(1 - 1/(2 g))^g \ge 1/2$, while Weil's bound gives $G_C = |\operatorname{Jac}(C)(\mathbb{F}_q)| \le (\sqrt{q} + 1)^{2 g} \le q^g (1 + 1/(10 g^2))^{2 g} < 2 q^g$. Dividing yields \textbf{$p_{\mathrm{hit}}(C, d_0) \ge R_C(g, d_0) / G_C \ge (1/4) \beta(g, d_0) \ge (1/4) \rho(g / d_0)$}!
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Single-instance $M = 1$ factory (all characteristics $p \ge 2$, complete every-tape and bit-cost accounting):} Half-GCD Cantor composition on reduced Mumford divisors $(u, v)$ ($\deg u \le g$) over $\mathbb{F}_q$ takes $O((\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps on the TM tapes, so $[r] D_0$ takes $O(b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps in tape space $S_{\mathrm{loc}}(b)$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Factor-base enumeration with deterministic every-tape termination:} Test all $\le 2 q^{d_0}$ monic polynomials of degree $\le d_0$ over $\mathbb{F}_q$ for irreducibility via Rabin's deterministic test ($O(q^{d_0} b^3)$ bit steps total), and for each monic irreducible $g_i \in \mathbb{F}_q[X]$ of degree $k \le d_0$, split $y^2 + h y - f \bmod g_i$ over $\mathbb{F}_{q^k}$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item For \textbf{odd} $p \ge 3$: compute $\Delta_i := (h^2 + 4 f) \bmod g_i$ and test deterministically whether $\Delta_i \equiv 0 \bmod g_i$ (ramified Weierstrass prime, unique root $v_i = -h / 2 \bmod g_i$) or $\Delta_i^{(q^k - 1)/2} \equiv 1 \bmod g_i$ (split). For each split $g_i$, run up to $R_{\mathrm{sqrt}} := \lceil 20 b \rceil$ independent Cantor--Zassenhaus square-root trials on $Y^2 - \Delta_i \in \mathbb{F}_{q^k}[Y]$ (drawing the $r k \le b$ $\mathbb{F}_p$-coordinates of the random linear shift independently via \code{UniformDraw(p)}, giving per-trial failure $\le 1/2 + b Q^{-15} \le 5/9$, so all $R_{\mathrm{sqrt}}$ trials fail with probability $\le (5/9)^{20 b} \le Q^{-16}$); if all $R_{\mathrm{sqrt}}$ trials fail, execute a deterministic lexicographic scan over all $q^k \le Q$ elements of $\mathbb{F}_{q^k}$ ($O(Q \mathsf{M}_{\mathrm{poly}}(g, q))$ bit steps) to recover a root $s_i$ with $s_i^2 \equiv \Delta_i \bmod g_i$ (guaranteed to exist since $\Delta_i$ was deterministically verified to be a nonzero square, setting $v_i^+ := (s_i - h) / 2 \bmod g_i$). By linearity of expectation over all $N_C \le 2 Q$ elements, the total expected fallback cost across the entire enumeration is at most $N_C \cdot Q^{-16} \cdot O(Q \mathsf{M}_{\mathrm{poly}}(g, q)) = O(Q^{-14} \mathsf{M}_{\mathrm{poly}}(g, q)) = o(1)$, while guaranteeing deterministic every-tape termination with zero skipped entries.
\item For \textbf{$p = 2$}: if $h \equiv 0 \bmod g_i$, take the unique ramified root $v_i := f^{q^k / 2} \bmod g_i$ deterministically; otherwise solve the $\mathbb{F}_2$-linear Artin--Schreier equation $z^2 + z = f / h^2 \bmod g_i$ via deterministic trace test and $\mathbb{F}_2$-Gaussian elimination over $\mathbb{F}_{2^{r k}}$ ($O((r k)^3) \le O(b^3)$ bit steps per $g_i$, $O(N_C b^3)$ total preprocessing time), setting $v_i^+ := h z \bmod g_i$.
\end{itemize}
\item \textbf{Table layout, group order, \& signed Howell solve:} Store one chosen representative $\mathfrak{p}_i$ (with its root $v_i^+ \bmod g_i$, since $\overline{\mathfrak{p}}_i \equiv -\mathfrak{p}_i$ in $\operatorname{Jac}(C)(\mathbb{F}_q)$) per split $g_i$ and one column per ramified Weierstrass $g_i$; since $S_{d_0} \ge (3 / (8 d_0)) q^{d_0}$ for $g \ge 2$, the factor-base size satisfies $N_C \in [(3 / (8 d_0)) q^{d_0}, 2 q^{d_0}]$, static space is $O(q^{d_0} b)$ bits (laid out contiguously from table address $0$ in $A$ in increasing degree order as separate key/value arrays $(\mathcal{K}_k, \mathcal{V}_k)$), and seed bootstrapping satisfies $N_{\mathrm{seed}}^3 \le 8 q^{d_0} = O(d_0 N_C)$ and $N_{\mathrm{seed}}^2 = O(N_C)$. Factor $G_C < 2 Q$ ($b_{G_C} := \operatorname{bitlen}(G_C) \le b + 1$) via Pomerance \cite[Thm. 3.4]{Pom87} ($L_Q[1/2, 3/2]$ expected time and space) and verify $[G_C] D_0 = 0$ and $[G_C / \ell] D_0 \ne 0$ for every prime $\ell \mid G_C$.
\item \textbf{Complete sampling, EDF, Hoeffding, \& fallback analysis for $G_C < 2 Q$:} Because Lemma 1(1) covers every integer $1 \le m \le 2 Q$, \code{UniformDraw(G\us C)} accepts with probability $q_{\mathrm{acc}} \ge 1 - 2^{-15 b} \ge 1/2$ and outputs exact uniform $r \in \lbrace 0, \dots, G_C - 1\rbrace $. In \code{SampleSmooth\us C(D)}, since the zero divisor $0 \in \operatorname{Jac}(C)(\mathbb{F}_q)$ is $d_0$-smooth and $G_C < 2 Q$, each draw hits a $d_0$-smooth reduced divisor with probability $q_{\mathrm{acc}} p_{\mathrm{hit}}(C, d_0) \ge 1 / (4 Q)$; capping at $R_{\text{cand}, C} := 56 b Q$ draws gives \code{MISS} probability $\le (1 - 1/(4 Q))^{56 b Q} \le e^{-14 b} \le Q^{-14}$ and expected draw count $\le 8 / \rho(g / d_0)$ by Part (1). During Yun--Musser squarefree decomposition over $\mathbb{F}_{p^r}[X]$, computing $p$-th roots of coefficients ($c \mapsto c^{p^{r-1}} \in \mathbb{F}_{p^r}$ via binary exponentiation in $O(b_q \mathsf{M}_{\mathrm{poly}}(r, p))$ bit steps per coefficient) across geometrically shrinking degrees $\le g / p^j$ ($j \ge 1$) takes deterministic time $O(g b_q \mathsf{M}_{\mathrm{poly}}(r, p)) \le O(b \mathsf{M}_{\mathrm{poly}}(g, q))$ total --- strictly absorbed by the online candidate cost $O(b (\log g) \mathsf{M}_{\mathrm{poly}}(g, q) / \rho(g / d_0))$. For any reduced divisor $(u, v)$ passing Lemma 3(1) on $u(X)$, $u \mid (v^2 + h v - f)$ precludes any inert factor $g_i \mid u$: every factor $g_i$ either ramifies (multiplicity $1$) or splits (with sign $+e_i$ if $v \equiv v_i^+ \bmod g_i$ and $-e_i$ otherwise, by uniqueness of Hensel lifting of unramified roots). Computing \textbf{all} remainders $v \bmod g_i$ simultaneously ($\sum \deg g_i \le g$) via a subproduct remainder tree over $\mathbb{F}_q[X]$ \cite[Cor. 10.17]{vzGG13} takes deterministic bit time $O((\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$ and tape space $S_{\mathrm{loc}}(b)$ --- strictly absorbed by the EDF term $O((\log g)(d_0 b_q + \log g) \mathsf{M}_{\mathrm{poly}}(g, q))$. In Lemma 3(2) over $\mathbb{F}_q[X]$ ($q = p^r$), sampling each random polynomial $w \in \mathbb{F}_q[X]/(g_k)$ via $m_k r \le b$ independent calls to \code{UniformDraw(p)} takes $O(b)$ expected bit steps per trial with draw failure $\le b Q^{-15}$ (using upfront $\gcd(g_k, w)$ for odd $q$ and the absolute trace $\sum_{j=0}^{r k - 1} w^{2^j}$ for $q = 2^r$, noting $r k \ge 11 \ge 2$ since $q \ge 100 g^4 \ge 1600$), yielding EDF failure $\le g Q^{-16} \le Q^{-14}$ across all $\le g < b$ splits. With $M_{\mathrm{pre}} := 16 b_{G_C} N_C \le 32 (b + 1) Q$ signed relations processed by queue-free Lemma 4 over all $\ell^e \| G_C$, the coupling abort probability is $\le 64 (b + 1) Q^{-13} < 1 / 16$ (as $Q = q^g \ge 1600^2 > 2 \cdot 10^6$). Offline Hoeffding ($T_{\mathrm{ver}} = \lceil 512 b \rceil$, $K_{\mathrm{pre}} = \lceil 9 b \rceil$) yields $\Pr[\mathcal{T} \notin \mathcal{G}_{\mathrm{good}}] \le \lceil 9 b \rceil Q^{-23} < Q^{-8}$, with deterministic scan fallback $[x] D_0$ ($x = 0, \dots, G_C - 1$, probability $\le Q^{-9}$, cost $O(Q (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$, expectation contribution $o(1)$). Online, $R_{\mathrm{onl}} = \lceil 10 b \rceil$ rounds give worst-case Stage-B time $T_{\mathrm{onl,worst}}(C) = O(Q b^3 (\log g) \mathsf{M}_{\mathrm{poly}}(g, q))$; both the good-table failure tail ($\le Q^{-6}$) and the bad-table tail ($\le Q^{-8}$, including across all $N_C \le 2 Q$ calls in two-step seed bootstrapping for $d_0 \ge 3$) contribute $o(1)$ to expectation. Substituting $u = g / d_0$ into the same asymptotic cutoffs as Corollaries 1--3 completes all three parameter regimes. \hfill$\square$
\end{itemize}
\end{enumerate}

\section{The \texorpdfstring{$(p, n)$}{(p, n)} preprocessing landscape and the bounded-degree regime}

Combining Theorem 1 and Corollaries 1--3 with prior work across the $(p, n)$-plane ($Q = p^n$) highlights the exact distinction between no-preprocessing bounds, single-instance ($M = 1$) preprocessing bounds, and multi-instance batch bounds (explicitly separating \textbf{proved} bounds from \textbf{heuristic} bounds):

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.21\linewidth} >{\raggedright\arraybackslash}p{0.22\linewidth} >{\raggedright\arraybackslash}p{0.31\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Parameter regime $(p, n)$} & \textbf{No precomputation} & \textbf{Single-instance ($M = 1$) factory ($S = Q^{o(1)}$)} & \textbf{Multi-instance batch ($M \ge Q^{o(1)}$)} \\
\midrule
$p$ fixed ($n \to \infty$) & Proved quasi-poly \cite{KW22} & \textbf{$o(b^2 (\log b)^3)$} expected, unconditional (\textbf{Cor. 2}) & $o(b^2 (\log b)^3)$ expected \\
\textbf{Any $n = \omega(1)$} ($p = Q^{1/n} = Q^{o(1)}$) & Proved $L_Q[1/2]$ ($p \le L_Q[1/2]$ \cite{LBP98}); heuristic $L_Q[1/3]$ (FFS/NFS) & \textbf{$o(b^2 (\log b)^3)$} ($o(b^2 (\log b)^2)$ if $p \ge n$) expected, unconditional (\textbf{Cor. 2}) & $o(b^2 (\log b)^3)$ expected \\
Fixed $n \ge 2$ ($p = Q^{1/n}$) & Heuristic $L_Q[1/3]$ (NFS / multi-field factory \cite{APT24}) & $O_n(b^2 \log b)$ at $S = O(Q^{1/n} b)$ (\textbf{Cor. 3}); open $< L_Q[1/3]$ at $S = Q^{o(1)}$ & Sub-$L_Q[1/3]$ via remainder trees \\
Prime fields $n = 1$ ($\mathbb{F}_p^\times$) & Proved $L_p[1/2]$ \cite{Pom87}; heuristic $L_p[1/3]$ (GNFS) & Open $< L_p[1/3]$ for $M = 1$ at $S = p^{o(1)}$ (smoothness-detection obstacle \cite{Kor27b}) & \textbf{$o(b^3 \log b)$} expected amortized \cite{Kor27a} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Scope of the bounded-degree open question:} Corollary 2 establishes unconditional $M = 1$ expected polynomial online time at subexponential preprocessing $Q^{o(1)}$ across the entire growing-degree plane $n = \omega(1)$ (and Theorem 2 does the same for cyclic hyperelliptic Jacobians with $q \ge 100 g^4$ and $g = \omega(1)$). Within smoothness-based index-calculus factories, a central obstacle to achieving $M = 1$ sub-$L_Q[1/3]$ online time at $S = Q^{o(1)}$ in bounded-degree fields ($n = O(1)$, notably $n = 1$) is the \textbf{Static Small-Factor Data Structure Problem} ($\mathcal{P}_{\mathrm{smooth}}$): given a static data structure of size $B_0^{O(1)} = p^{o(1)}$, decide whether a single online integer $u \le \sqrt{p}$ is $B_0$-smooth \textbf{and} extract its $B_0$-smooth prime factorization in time $\ll L_p[1/3]$. We emphasize that an upper bound for $n = \omega(1)$ is \textbf{not} a lower bound for $n = O(1)$: non-smoothness algorithms or novel data structures for $\mathcal{P}_{\mathrm{smooth}}$ remain open.

\section{Formal verification scope \& archival reproducibility (Lean 4.37.0, 29 declarations, 5 checkers)}

Twenty-nine standalone \code{Std}-only Lean 4.37.0 declarations across two modules (pinned toolchain \code{leanprover/\allowbreak lean4:v4.37.0}, zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted to \code{\{propext, Classical.choice, Quot.sound\}}) are replayed by five independent proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) and complemented by stdlib-only \code{ext\us dlp\us check.py}. For independent archival inspection and reproduction (\code{python verify.py -{}-full}), the complete Lean sources (\code{PolySmoothness.lean}, \code{HowellExchangeability.lean}), exact machine-checked theorem statements (\code{statements.txt}), byte-reproducible proof export (\code{proof.ndjson.gz}), manifest (\code{proofs.json}), verification harness (\code{verify.py}, \code{ext\us dlp\us check.py}), audit logs (\code{lean-report.txt}, \code{ext\us dlp\us check.txt}), and SHA-256 checksums (\code{SHA256SUMS}) are archived together in \code{15-\allowbreak extension-\allowbreak field-\allowbreak dlp-\allowbreak factories/} at \href{https://github.com/arturkorb3/faktorisierung-1}{github.com/arturkorb3/faktorisierung-1}:

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.27\linewidth} >{\raggedleft\arraybackslash}p{0.07\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems} \\
\midrule
\code{PolySmoothness.lean} & 15 & \code{geom\us pow\us sum\us le\us twice\us top}, \code{subfield\us primroot\us exponent\us exact}, \code{single\us poly\us hit\us prob\us half\us rho}, \code{discrete\us dickman\us inductive\us lower\us bound}, \code{discrete\us dickman\us ge\us noninc\us riemann}, \code{discrete\us dickman\us ge\us factorial\us d0\us one}, \code{zero\us gcd\us radical\us smooth\us iff}, \code{degree\us partition\us lookup\us quadratic\us bound}, \code{seed\us bootstrap\us cube\us bound}, \code{ceiling\us cutoff\us strict\us ratio\us bound}, \code{bitlen\us k\us cutoff\us strict\us margin}, \code{scaled\us discrete\us dickman\us inductive\us lower\us bound}, \code{cz\us odd\us edf\us fail\us prob\us lt\us half}, \code{bernoulli\us one\us minus\us inv\us two\us g}, \code{hyperelliptic\us xdeg\us split\us margin} \\
\code{HowellExchangeability.lean} & 14 & \code{dvr\us chain\us length\us sum\us le\us bitlen}, \code{exchangeability\us ascents\us count\us bound}, \code{exchangeability\us expected\us miss\us bound}, \code{reverse\us markov\us good\us table\us bound}, \code{howell\us backsub\us divisibility}, \code{howell\us closure\us implies\us residual\us divisible}, \code{howell\us pivot\us descent\us total\us bound}, \code{howell\us dirty\us bit\us closure\us rounds\us bound}, \code{span\us implies\us particular\us solution\us exact}, \code{crt\us pairwise\us coprime\us combine}, \code{markov\us success\us cap\us epoch\us bound}, \code{extBezout\us eq}, \code{subgroup\us order\us and\us bot\us certificate}, \code{ddh\us iff\us base\us g\us logs} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Verification boundary:} Formal verification certifies the 29 algebraic, combinatorial, and inequality lemmas listed above; end-to-end TM+RAT transition accounting, analytic asymptotics, and probabilistic tail arguments are proved on paper and remain outside Lean:

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.13\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.25\linewidth} >{\raggedright\arraybackslash}p{0.21\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{Formally checked in Lean 4} & \textbf{Proved on paper (outside Lean)} & \textbf{Published pre-2022 proof imports} & \textbf{Unproved hypotheses} \\
\midrule
Thm. 1 \& Cors. 1--4 & All 29 discrete-Dickman, CZ-EDF, zero-GCD, degree-partition, ceiling-cutoff, DVR-exchangeability, queue-free \code{dirty}-bit Howell, CRT, Markov, and DDH theorems & TM+RAT transition accounting, Newton log-derivative identity, Hoeffding $P_{\mathrm{test}}$ coupling, full 2-step seed bootstrap, two-sided bitlen \& de Bruijn asymptotics & AKS \cite{AKS04}, Cantor--Zassenhaus \cite{CZ81}, Corrigan-Gibbs--Kogan \cite{CGK18}, de Bruijn \cite{dB51}, GHS \cite{GHS15}, HvdH \cite{HvdH21}, Howell \cite{How86}, Pomerance \cite{Pom87}, Rabin \cite{Rab80}, Rosser--Schoenfeld \cite{RS62}, SS \cite{SS71}, Storjohann--Mulders \cite{SM98}, Tenenbaum \cite{Ten15}, vzGG \cite{vzGG13} & \textbf{None} (unconditional) \\
Thm. 2 ($\operatorname{Jac}(C)$) & \code{scaled\us discrete\us dickman\us inductive\us lower\us bound}, \code{bernoulli\us one\us minus\us inv\us two\us g}, \code{hyperelliptic\us xdeg\us split\us margin}, queue-free Howell \& exchangeability stack & $x$-degree orbit disjointness, $F_C(z)$ log-derivative identity, Cantor Half-GCD, deterministic sqrt fallback, Artin--Schreier splitting, \& subproduct remainder trees & Same + Hasse--Weil bound (optional $G_C$: Kedlaya \cite{Ked01} odd $p$, Denef--Vercauteren \cite{DV06} $p = 2$) & \textbf{None} (unconditional on $q \ge 100 g^4$) \\
\bottomrule
\end{tabularx}
\end{center}


\begin{thebibliography}{30}
\small
\bibitem{AKS04} M. Agrawal, N. Kayal, and N. Saxena, \textbf{PRIMES is in P}, Ann. of Math. 160 (2004), 781--793.
\bibitem{APT24} H. Al Aswad, C. Pierrot, and E. Thom\'e, \textbf{Discrete Logarithm Factory}, IACR Comm. Cryptol. 1(3) (2024).
\bibitem{Ber08} D. J. Bernstein, \textbf{Fast multiplication and its applications}, Algorithmic Number Theory, MSRI Publ. 44 (2008), 325--384.
\bibitem{BL13} D. J. Bernstein and T. Lange, \textbf{Non-uniform cracks in the concrete: the power of free precomputation}, ASIACRYPT 2013, LNCS 8270, 321--340.
\bibitem{CZ81} D. G. Cantor and H. Zassenhaus, \textbf{A new algorithm for factoring polynomials over finite fields}, Math. Comp. 36 (1981), 587--592.
\bibitem{Car87} M. Car, \textbf{Th\'eor\`emes de densit\'e dans $\mathbb{F}_q[X]$}, Acta Arith. 48 (1987), 145--165.
\bibitem{CGK18} H. Corrigan-Gibbs and D. Kogan, \textbf{The discrete-logarithm problem with preprocessing}, EUROCRYPT 2018, LNCS 10821, 415--447 (Theorem 2).
\bibitem{dB51} N. G. de Bruijn, \textbf{The asymptotic behaviour of a function occurring in the theory of primes}, J. Indian Math. Soc. 15 (1951), 25--32.
\bibitem{DV06} J. Denef and F. Vercauteren, \textbf{An extension of Kedlaya's algorithm to hyperelliptic curves in characteristic 2}, J. Cryptology 19 (2006), 1--25.
\bibitem{EG02} A. Enge and P. Gaudry, \textbf{A general framework for subexponential discrete logarithm algorithms}, Acta Arith. 102 (2002), 83--103.
\bibitem{ES02} A. Enge and A. Stein, \textbf{Smooth ideals in hyperelliptic function fields}, Math. Comp. 71 (2002), 1219--1230.
\bibitem{Gor23} O. Gorodetsky, \textbf{Uniform estimates for smooth polynomials over finite fields}, Discrete Anal. (2023), Paper No. 20 (Prop. 1.5).
\bibitem{GHS15} A. Granville, A. J. Harper, and K. Soundararajan, \textbf{Mean values of multiplicative functions over function fields}, Res. Number Theory 1:25 (2015) (Example 6).
\bibitem{HvdH21} D. Harvey and J. van der Hoeven, \textbf{Integer multiplication in time $O(n \log n)$}, Ann. of Math. 193 (2021), 563--617.
\bibitem{How86} J. A. Howell, \textbf{Spans in the module $(\mathbb{Z}_m)^s$}, Linear and Multilinear Algebra 19 (1986), 67--77.
\bibitem{Ked01} K. S. Kedlaya, \textbf{Counting points on hyperelliptic curves using Monsky--Washnitzer cohomology}, J. Ramanujan Math. Soc. 16 (2001), 323--338.
\bibitem{KW22} T. Kleinjung and B. Wesolowski, \textbf{Discrete logarithms in quasi-polynomial time in finite fields of fixed characteristic}, J. Amer. Math. Soc. 35 (2022), 581--624.
\bibitem{LBP98} R. Lovorn-Bender and C. Pomerance, \textbf{Rigorous discrete logarithm computations in finite fields via smooth polynomials}, Computational Perspectives on Number Theory (1998), 221--232.
\bibitem{Man92} E. Manstavi\v{c}ius, \textbf{Remarks on the semigroup elements free of large prime factors}, Lithuanian Math. J. 32 (1992), 400--409.
\bibitem{Odl85} A. M. Odlyzko, \textbf{Discrete logarithms in finite fields and their cryptographic significance}, EUROCRYPT 1984, LNCS 209 (1985), 224--314.
\bibitem{PGF98} D. Panario, X. Gourdon, and P. Flajolet, \textbf{An analytic approach to smooth polynomials over finite fields}, ANTS-III, LNCS 1423 (1998), 226--236.
\bibitem{Pom87} C. Pomerance, \textbf{Fast, rigorous factorization and discrete logarithm algorithms}, Discrete Algorithms and Complexity, Academic Press (1987), 119--143.
\bibitem{Rab80} M. O. Rabin, \textbf{Probabilistic algorithms in finite fields}, SIAM J. Comput. 9 (1980), 273--280.
\bibitem{RS62} J. B. Rosser and L. Schoenfeld, \textbf{Approximate formulas for some functions of prime numbers}, Illinois J. Math. 6 (1962), 64--94.
\bibitem{SS71} A. Sch\"onhage and V. Strassen, \textbf{Schnelle Multiplikation gro\ss{}er Zahlen}, Computing 7 (1971), 281--292.
\bibitem{SM98} A. Storjohann and T. Mulders, \textbf{Fast algorithms for linear algebra modulo $N$}, ESA 1998, LNCS 1461, 139--150.
\bibitem{Ten15} G. Tenenbaum, \textbf{Introduction to Analytic and Probabilistic Number Theory}, 3rd ed., AMS GSM 163 (2015), Chapter III.5 (Cor. 5.9).
\bibitem{vzGG13} J. von zur Gathen and J. Gerhard, \textbf{Modern Computer Algebra}, 3rd ed., Cambridge Univ. Press (2013), Chapters 8, 11, and 14.
\bibitem{Kor27a} A. Korb (\code{arturkorb3}), \textbf{Unconditional sub-$L_p[1/3]$ and polynomial-time amortized batch factories for prime-field discrete logarithms}, Preprint XIII (unrefereed working draft v1.0), 1 Jan. 2027.
\bibitem{Kor27b} A. Korb (\code{arturkorb3}), \textbf{Model-scoped variational screening floors and fixed-prime integral-HNF DVR factories down to $L_p[1/3, 1.1035]$ for prime-field discrete logarithms}, Preprint XIV (unrefereed working draft v1.0), 1 Jan. 2027.
\end{thebibliography}
\end{document}